\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=15pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{163F67}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,pdfauthor={Christopher D. Long},pdftitle={Mahler's classification in the algebraic closure of the field of E-values and Mahler values},pdfkeywords={S-numbers, E-functions, Mahler functions, Diophantine approximation}}
\newcommand{\Q}{\mathbb Q}\newcommand{\A}{\overline{\mathbb Q}}
\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\Span}{\operatorname{span}}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks
\newcommand{\E}{\mathcal E}

\newcommand{\width}{\operatorname{width}}

\newcommand{\Res}{\operatorname{Res}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Mahler's classification in the algebraic closure\\[3pt] of the field of $E$-values and Mahler values\par}
\medskip
{\large Christopher D. Long\par}
\medskip
{\small 22 December 2026 \enspace $\cdot$ \enspace \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\end{center}
\begin{abstract}
We give a proof that every transcendental complex number $\xi$ algebraic over the field generated by Siegel $E$-values and Mahler values satisfies $w_n(\xi)\le C_\xi n$ for all $n\ge 1$, and hence is an $S$-number. We allow broad $E$-functions, arbitrary integer Mahler bases and finite values at algebraic arguments in the open unit disk for the Mahler functions. For the pure Mahler field we bound the degree of a space of moving coefficients in a single direction. A transverse expansion along an extreme ray reduces an order estimate on monomial curves to one variable. Simultaneous interpolation on a blown-up surface then treats all algebraic branches. For targets transcendental over the Mahler field we combine an order filtration with fixed-space simultaneous approximation for $E$-values.
\end{abstract}
\smallskip
{\small\noindent\textit{2020 Mathematics Subject Classification.} 11J82, 11J87, 11J91.\par
\par}
\section{Introduction}
Let $\A=\overline{\mathbb Q}$, and take algebraic closures inside $\C$. For a transcendental complex number $\xi$ let $w_n(\xi)$ be the supremum of $w$ for which
\[
                 0<|P(\xi)|<H(P)^{-w}
\]
for infinitely many $P\in\Z[T_0]$ of degree at most $n$, where $H$ denotes maximum coefficient modulus. The $S$-class in Mahler's classification \cite{Mahler} is characterized by $0<\limsup_n w_n(\xi)/n<\infty$. Pigeonholing the values of polynomials with coefficients between $0$ and $H$ in a square of side $O_{n,\xi}(H)$ gives $w_n(\xi)\ge(n-1)/2$. We address the upper bound.

A $q$-Mahler function is a power series over $\A$ satisfying
\[
          \sum_{i=0}^r a_i(z) f(z^{q^i})=0,\qquad
          q\in\Z,\quad q\ge2,\quad a_i\in\A[z],\quad a_0a_r\ne0.
\]
Such series converge near zero and extend meromorphically to the open unit disk. Let $\M$ be the field over $\A$ generated by their finite values at algebraic points of that disk, for all $q$. A broad Siegel $E$-function is a series $\sum_{j\ge0} a_j z^j/j!$ over a number field satisfying a nonzero linear differential equation over $\A(z)$ for which the logs of the maximum of $1$ and all conjugate sizes through index $j$, and of the least common denominator through that index, are $o(j\log j)$. Write $\E$ for the field over $\A$ generated by the values of these functions at algebraic arguments.
\begin{thm}\label{main}
For every transcendental $\xi\in\overline{\E\M}$ there exists $C_\xi>0$ such that
\[
                            w_n(\xi)\le C_\xi n\qquad(n\ge1).
\]
\end{thm}
The constant can depend on the target. Each target uses only finitely many generators. We make no effectivity assertion and allow the initial height in a fixed degree to depend on that degree.

\paragraph{Earlier results.}
Adamczewski and Faverjon formulated the $S$-number question for individual transcendental $E$- and Mahler values and obtained algebraic independence measures for both classes \cite[Conjecture 2.1 in v1]{AFM}. Wachs \cite[Theorem 1.1]{W} established the linear exponent for an individual transcendental Mahler value. We use his finite-jet and triangular reductions, based in part on the work of Faverjon and Roques \cite[Theorem 18]{FR}, and adapt his rate argument to a function field. Adamczewski and Faverjon's disjointness theorem \cite[Theorem 1.1]{Purity} separates the value algebras attached to inequivalent pairs of bases and arguments. Their lifting theorem \cite[Theorem 2]{AF} is used at regular iterates.

On the $E$-side Barez \cite{Barez} treats the full algebraic closure of the $E$-value field and gives more precise bounds there. His simultaneous approximation construction builds on Chudnovsky, Fischler and Rivoal \cite{CFR}. For related work on automatic expansions see \cite{Digits}. The earlier paper \cite{Long} proves linear disjointness of the two value fields and records the specific fixed-space estimate used below. Linear disjointness alone does not control small nonzero values of integer polynomials. The further issue here is to retain linear growth under arbitrary finite combinations of Mahler classes, algebraic extension and adjoining $E$-values.

\paragraph{Examples.}
For $F_q(z)=\sum_{j\ge0}z^{q^j}$ the identity $F_q(z)=z+F_q(z^q)$ puts these series in the indicated class. The theorem applies to every transcendental element algebraic over
\[
    \A\big(e,F_2(1/2),F_2(1/3),F_2(1/6),F_3(1/2),F_5(1/6)\big).
\]
Here three arguments at one base are related by multiplication, while two different bases share an argument. For a concrete transcendental example, $e+F_2(1/2)+F_3(1/2)$ is transcendental by \cite[Theorem 1]{Long} and the transcendence of $e$.

\paragraph{Strategy.}
We first treat $\xi\in\overline{\M}$. The proof measures the space of relations among monomials in moving test coefficients. Four points are important.
\begin{enumerate}
\item A cube cut by parallel lattice hyperplanes controls precisely the degree needed on a monomial curve. Different bases may have limiting unit vectors with a common real kernel.
\item At a single base the leading part can consist of several characters of the same size. We show that after character extraction their coefficients come from a fixed field of sequences of small height. We retain relations between these small fields on a joint subsequence.
\item A generic positive weight vanishing on a chosen extreme ray replaces independent coordinate variables. The first transcendental coefficient in the transverse expansion has a one-variable order estimate.
\item Only a finite set of open conditions on the small parameters is needed for a fixed test degree and a fixed scale divisor. We keep the distinguished base at its original scale and move the other indices backwards. Constants in the exponent are independent of these delays.
\end{enumerate}
The pure argument ends in Section~\ref{assemble}. The remaining targets are transcendental over $\M$. Section~\ref{mixed} treats them by compressing a resultant in a filtered algebra of sequences. Appendices~\ref{appfd}--\ref{apprates} establish the arithmetic estimates used in the pure proof independently of Theorem~\ref{main}. We use absolute logarithmic heights throughout, with the ordinary extensions of the local absolute values and local weights $[K_v:\Q_v]/[K:\Q]$.

\section{A linear estimate over a rational function field}\label{univ}
Let $k$ be an algebraically closed constant field of characteristic zero containing $\A$. We use Laurent and Puiseux series with the order at zero, normalized by $\ord X=1$.
\begin{prop}\label{zero}
Let $f$ be transcendental over $k(X)$ and algebraic over the extension of $k(X)$ generated by finitely many one-variable $q$-Mahler germs over $\A$. For every $n\ge1$ and $0\ne P\in k[X,T]$ of $T$-degree at most $n$,
\[
                \ord P(X,f)\le C n\deg_X P+C_n.
\]
Here $C$ is independent of $n$. The constants are unchanged under isomorphisms of constant fields preserving the data.
\end{prop}
\begin{proof}
We detail the function-field adaptation of Wachs's rate argument. A fixed power substitution makes all required ramifications integral, including the ramification of the gauges. We continue to use $X$ for the new variable. Constants in the assertion absorb this substitution.

First, for any fixed list $c_i$ algebraic over the indicated field, a nonzero $\sum_i p_i(X)c_i$ with $\deg p_i\le m$ has order at most $O_c(m+1)$. Take the norm in a fixed finite extension and clear a fixed denominator. Other conjugate factors have orders bounded below by a fixed constant. It suffices to treat a polynomial row times a fixed analytic Mahler column $F$ satisfying $F(X)=A(X)F(X^q)$, by taking tensor powers, direct sums, and clearing poles. Write $A=B/D$ with polynomial entries after clearing. For a row $p$, the order of $DpF$ is the minimum of
\[
              j+q\ord(p_j F),\quad
              pB=\sum_{j=0}^{q-1}X^j p_j(X^q),
\]
over surviving rows. The new degrees are at most $(m+\deg B)/q$. Iterating $\lceil\log_q(m+1)\rceil$ times leaves bounded degrees, for which a finite jet detects nonzero elements by finite dimension. This proves the fixed-list estimate.

Put $x_j=X^{q^j}$. In each block write the gauge identity in the form
$G(x)B(x)=A(x)G(x^q)$, absorbing power substitutions in $A$. Here $G^{\pm1}$ are convergent Laurent matrices, $B$ is polynomial in $x^{-1}$ with invertible constant diagonal blocks and only strictly upper blocks at negative powers \cite[Lemma 3.2]{W}. With $U_0=I$, $U_{j+1}=U_jB(x_j)$, the iterated transition is
\[
 V_j=A(X)\cdots A(X^{q^{j-1}})=G(X)U_jG(x_j)^{-1}.
\]
Take $y_j$ to include $X$, the $V_j$ and $U_j$. All are rational functions of $X$ with a common polynomial denominator and numerator and denominator degrees $O(q^j)$. The original generators are entries of $V_j F(x_j)$. The fixed series $G(X)$ are themselves Laurent Mahler germs by vectorizing the gauge identity.

On a fixed arithmetic progression in $j$, every polynomial test in $x_j^{\pm1},y_j,f$ over $k$ is either eventually zero or has a finite limit of its order divided by $q^j$. Here are details to justify this transfer of the rate. For Laurent tests in $x_j,U_j$ with arbitrary fixed scalar coefficients in an extension of $\A(X)$, expand the coefficients in a basis over $\A(X)$. For the resulting rational identities embed the finite algebraic data of the map into an unramified odd local field at a good prime away from $q$ and specialize $X$ to a transcendental unit over $\A$ in that field. This detects rational identities exactly. The map $(x,U)\mapsto(x^q,UB(x))$ on the torus times matrix space has invertible derivative on the integral orbit modulo that prime. After entering a cycle and taking a further common power, its return on each residue ball in normalized coordinates is coefficientwise the identity modulo the prime. Indeed its first return reduces to an invertible affine map on the normalized ball. The binomial series of iterated differences then interpolates the returns on $\Z_p$, each difference gaining a factor $p$, and Strassmann gives the eventual alternative on every residue progression, as in Appendix~\ref{apprates} (see also \cite{BGT}). The modulus is independent of the test. Constants outside the field of definition of the orbit may first be expanded over that field.

For a surviving Laurent test with coefficients from the fixed algebraic extension of the Mahler field just used, expand the last $m$ triangular factors. The exponents of $x_j$ lie in a fixed compact well-ordered subset of $\Z[1/q]$, formed from finitely many starting integers by addition of boundedly many terms $-u/q^i$, with $u$ in a fixed finite set of nonnegative integers and $i\ge1$. Each negative-power choice strictly increases a block index. A partial sum below a cut off this support stabilizes under refinement because later changes are $O(q^{-m})$. Its eventual status is decided on the shifted progression. Let $\lambda$ be the infimum of cuts with surviving partial sum. It lies in the support, and a cut in the gap just above it has a surviving sum. Take a cut just below it at distance at most $\epsilon$. The band between these cuts, divided by $x_j^\lambda$ for large enough $m$, is nonzero eventually and is a fixed-list combination with Laurent polynomial coefficients in $X$ having exponents bounded in modulus by
\[
                   (\epsilon+C q^{-m})q^j+O_m(1).
\]
Indeed $U_{j-m}$ occurs to bounded degree, and all exponents in the band lie between $\lambda-\epsilon$ and $\lambda$. The fixed-list estimate bounds the absolute order of this quotient by $O((\epsilon+q^{-m})q^j)+O_m(1)$, with the list independent of $m$. The terms above the upper cut have larger order by a fixed multiple of $q^j$ for large $m$. This gives limit $\lambda$. Finally truncate the Laurent series $G(x_j)^{-1}$ in a general test. The original test when nonzero has order at most $C' q^j$ by the fixed-list estimate and clearing the rational denominators. Truncate with error of order $>(C'+2)q^j$. If the truncated test vanishes eventually or has limiting rate $>C'+1$, the original is eventually zero. Otherwise the rates agree.

For clarity we finish the contact and transfer argument. Work with sequences on this progression modulo eventual equality. The ring generated by $x,y$ is a domain by the alternative, and $x$ is transcendental over $k$. Use an equation of degree $h$ for $f$ over the field of the given generators. Clearing denominators and multiplying by a fixed leading coefficient to power $d$, reduce $1,f,\ldots,f^{d-1}$ to $h$ terms with coefficients polynomial in the original generators and $X$. These become polynomials of some degree $l_d$ in $y$, with series coefficients analytic in $x$. Choose monomial bases for the spaces of $y$-degree $\le l$ and $\le l+l_d$ over $k(x)$, with dimension ratio at most two, by the Hilbert polynomial for large $l$ at fixed $d$. Clear a fixed polynomial denominator in $x$ for the finitely many products of the smaller basis with monomials through degree $l_d$.

Take $Q(T)$ of degree below $d$ with coefficients in the smaller basis times polynomials of $x$-degree $\le m$. In each of the $h$ remainders kill the cleared coefficients in the larger basis through order $\lfloor dm/(4h)\rfloor-1$. There are strictly fewer equations than unknowns. The resulting nonzero polynomial evaluates eventually to a nonzero polynomial $Q_j(T)$ over $k(X)$, and $Q_j(f)\ne0$ by transcendence. Removing the fixed factors and evaluating the tails costs $O_d(q^j)+O_{d,m}(1)$ in order. Thus for sufficiently large $m$ at fixed $d$,
\[
 L_j=\ord Q_j(f)\ge cdm q^j,\qquad
 \deg_X(D_jQ_j),\ \deg D_j\le Bm q^j
\]
with nonzero polynomial denominator $D_j$ and fixed positive $c,B$. The existence of the positive limiting rate gives a first crossing $Y\le L_j\le C_0Y$ for every sufficiently large $Y$, with $C_0$ depending only on the progression and base.

Take an irreducible test of positive $T$-degree $n$ and large $X$-degree $m_0$. Choose $d=A n$ with $c A> 8B$, and $Y=4dm_0$. The resultant with $D_j Q_j$, when nonzero, has $X$-degree at most $dm_0+nBm q^j\le 3 L_j/8$. Its order is at least the smaller evaluated order minus $O_{d,f}(1)$ by the polynomial Bezout identity, allowing poles of $f$. Otherwise the test divides the cleared polynomial in $k[X,T]$ by primitivity. The evaluated quotient has order bounded below by $-O_{d,f}(1)$, and the clearing denominator costs at most $Bm q^j$. This gives the assertion for irreducibles. For bounded $m_0$ at fixed $n$ use finite-dimensional jet detection. Sum over factors, treating the content separately.
\end{proof}

\section{Directional arithmetic rank}\label{st}
Let $T\to\infty$ be a scale, and $Z=(Z_1,\ldots,Z_b)$ sequences of units outside a fixed finite set $S$ of places of a number field $K$. Include all infinite places in $S$. Assume heights $O(T)$ and limits
\[
    w_v=\lim -T^{-1}(\log|Z_i|_v)_i,\qquad w=w_*
\]
at a distinguished infinite place $*$. We use ordinary local absolute values with weights $d_v=[K_v:\Q_v]/[K:\Q]$. Thus $\sum_v d_v w_v=0$. Let $L$ be a field generated over $K$ by a fixed finite tuple of $K$-valued sequences of logarithmic height $o(T)$. All its fixed elements have this property. Assume $Z$ algebraically independent over $L$. These fields and any further sequences used in this section are taken on a subsequence deciding eventual zero or eventual nonzero for each polynomial over $K$ in the data. This is possible by countability. The generated ring modulo eventual equality is then a domain.

Take a nonzero column $u$ of $D$ further sequences over $K$, with a common rational integer denominator, both the denominator and the cleared house at most $e^{HT}$, $H\ge1$. Put
\[
 r=\dim_{L(Z)}\Span\{u_i\},\qquad
 V=\{v\in L(Z)^D:\ a v=0\text{ whenever }a u=0,\ a\in L(Z)^{1\times D}\}.
\]
Let $\Pi$ be the convex hull of all exponents in the primitive polynomial Pl\"ucker coordinates of $V$, after clearing common factors. Translation of $\Pi$ by a monomial has no effect on its widths. Write $\nu$ for minimum $w$-weight on Laurent polynomials with coefficients in $L$, extended by subtraction to fractions, and $B_0$ for a basis matrix of $V$ normalized at a minor of minimum valuation to contain an identity block. Its entries have nonnegative valuation.

\begin{prop}\label{budget}
Suppose $G$ is a matrix of Laurent polynomials over $L$ and the entries of $G(Z)u$ have logarithmic size at most $-ET+o(T)$ at $*$, where $E>0$. Then
\begin{align}
 \width_w(\Pi)&\le C rH,\label{degree}\\
 \max_{j,I,J}\{jE-\nu(\det(GB_0)_{I,J})\}&\le C rH .\label{gain}
\end{align}
Include the empty minor. The constant depends only on $K,S$ and the chosen place. In the maximum, $I,J$ have cardinality $j$ and a zero determinant has valuation $+\infty$. In particular no lower bound on the angle between any of the $w_v$ enters.
\end{prop}
\begin{proof}
We record the form of the Subspace Theorem used below. If $N$ $S$-integral sequences of log height $O(T)$ are independent over $L$, and at each $v\in S$ a basis of $N$ forms over $L$ has evaluation log bounds $c_{iv}T+o(T)$, then $\sum_{i,v}d_v c_{iv}\ge0$. To reduce to fixed forms, adjoin the coefficients to the finite list of small generators. Take a $K$-basis from their monomials through degree $l$ of size $h_l$. Multiply the $N$ coordinates by the basis at level $l+1$ and the forms by the basis at level $l$. The $N h_l$ resulting forms at each place are independent over $K$ by the original invertibility. Complete by coordinates. Common integer clearing of the fixed monomial list costs $o(T)$. The extra rows have a common upper exponent independent of $l$, and $h_{l+1}/h_l\to1$ by the Hilbert polynomial. A strictly negative sum would remain negative at a large fixed level. The classical number-field Subspace Theorem \cite{ST}, after local normalization, contradicts independence on the extracted sequence. Indeed $S$-integrality makes the product of the local sup norms at least the projective height, which is $\exp(O_l(T))$. Bounded projective heights are handled by Northcott, and dimension one by the product formula.

Let $W_N$ be the $L$-span of the rows $Z^\lambda u_i$ for $\lambda\in[0,N]^b\cap\Z^b$, of dimension $D_N=r(N+1)^b+O(N^{b-1})$. The estimate follows by taking $r$ independent coordinates below and clearing the fixed rational expressions of the others above. Let $P_N$ consist of sums of exponent vectors over the monomial bases of this space. Use a fixed reference basis cleared by the given denominator. At each place choose a monomial basis independently. Its individual exponents for the logarithmic upper bounds are $H-w_v\cdot\lambda$ at infinite places and $-w_v\cdot\lambda$ at finite places. Hence
\[
                \sum_{v\in S}d_v\max_{p\in P_N} w_v\cdot p\le D_N H.
\]
Subtract $w_v\cdot p_0$ in each maximum for a point $p_0$ minimizing $w\cdot p$. All terms are now nonnegative. In particular $\width_w(P_N)\le D_N H/d_*$.

We claim for every real direction $\omega$ that
\begin{equation}\label{width}
             \liminf_{N\to\infty} N^{-b}\width_\omega(P_N)
                         \ \ge\ \width_\omega(\Pi).
\end{equation}
First take a primitive integral direction $a$. In unimodular Laurent coordinates $x,Y_1,\ldots,Y_{b-1}$ with $x$ of $a$-degree one and $Y$ of degree zero, put
\[
           A_l=\dim_{L(Y)}\Span\{x^j u_i:0\le j\le l\}.
\]
For large $l$ this is $r(l+1)+\Delta$, with $\Delta=\width_a(\Pi)$. Indeed the relation module over $L(Y)[x]$ is saturated and free. Take a polynomial row basis with independent leading vectors by subtracting polynomial multiples until the degree sum stops decreasing. Combination degrees are the maxima of shifted row degrees. The degree sum is the maximal degree of a maximal minor, which by saturation and complementary minors is the primitive Pl\"ucker degree. The Laurent change preserves coprimality up to units and localization at $L[Y^{\pm1}]\setminus\{0\}$ preserves it as well. Removing the common power of $x$ leaves exactly the stated width. Counting relations proves the formula, also valid with empty relation module.

Choose a fixed $l$ large enough that the spans over $L(Y)$ for $-l\le j<0$ and $0\le j<l$ have intersection of dimension $\Delta$, by subtracting $A_{2l-1}$ from $2A_{l-1}$. Choose $\Delta$ independent elements in this intersection with expressions on both sides, clearing all $Y$-denominators. Their supports have a fixed bound $R$ in the original lattice. At a cut $a\cdot\lambda=k$ translate both expressions by each lattice vector $\lambda$ on the cut in $[R,N-R]^b$. The resulting elements are independent over $L$ since differences of translation vectors on one cut are distinct degree-zero monomials relative to a fixed translate, and the original elements are independent over $L(Y)$. They all lie in the intersection of the spans with degrees $<k$ and $\ge k$ in the cube.

The width of the basis sums in direction $a$ equals the sum over integer cuts of these intersection dimensions. Indeed a descending greedy basis selects the rank of each upper part there, and an ascending basis selects the complementary number after maximizing the lower part. Summing their differences counts the difference of weight sums. The intersections just constructed give at least $\Delta(N-2R+1)^b$. This proves \eqref{width} for rational directions by homogeneity.

To pass to real directions, the widths in each coordinate are $O(N^b)$ with constants allowed to depend on the fixed space. For a slab of length $l$ in that coordinate the rank is bounded above by $r(l+C)(N+C)^{b-1}$ by clearing rational expressions. Apply this to complementary slabs and subtract the full rank lower bound. Each intersection has dimension $O(N^{b-1})$. Thus the normalized widths are equi-Lipschitz. Rational approximation proves \eqref{width}, and \eqref{degree} follows.

For \eqref{gain}, diagonalize $GB_0$ over the valuation ring of $L(Z)$ by invertible integral row and column operations, choosing a minimum-valuation pivot at each step. Write $\lambda_i$ for the successive nonzero pivot valuations. The maximum in \eqref{gain} is $\sum_i(E-\lambda_i)_+$ by the determinantal ideals. Take the transformed rows of $G$ corresponding to $\lambda_i<E$, clearing the row operations by a common Laurent polynomial $D_0$ of valuation $c$. Every polynomial multiplier has valuation at least $c$. On $u$ the resulting log bounds are $-(E+c)T+o(T)$. Map a row $a'$ to $a'B_0$ followed by the integral column operation. Modulo the relations this map is injective. The new rows map to separate coordinate vectors with multipliers of valuation $c+\lambda_i$. An original monomial row has image of valuation at least its weight.

Take every translate of the new rows by monomials $Z^\mu$ in a cube trimmed by a fixed margin so all supports lie inside $[0,N]^b$. Give each provisional weight $w\cdot\mu+c+\lambda_i$. Any nonzero $L$-linear combination of these translates has image valuation exactly the smallest provisional weight used, by separate coordinates and distinct formal monomials. Run the descending greedy algorithm on all rows, giving translates priority at ties. None of the translates can be skipped, by the valuation assertion applied modulo higher original rows. The provisional total is at least the maximum original weight sum. At $*$ improve the weights on these translates by $E-\lambda_i$ each. At every other place keep the original maximizing basis for $*$, so that the original weights cancel globally. The common clearing costs at most $H$ at each infinite place per row. The product inequality gives
\[
           d_*(N-O(1))^b\sum_i(E-\lambda_i)_+\le D_N H.
\]
This proves the assertion.
\end{proof}

\paragraph{Sections on curves.}
Use integral directions $a$ with $a/m$ arbitrarily close to $w$ for positive integers $m$. In any fixed unimodular coordinates with first variable $X$ of positive limiting weight, take
\[
                X=s^{a_1},\qquad Y_j=t_j s^{a_{j+1}}
\]
for algebraically independent $t_j$. Here and below directions are expressed in the indicated coordinates. Signed exponents are allowed. The substitution is injective. The primitive Pl\"ucker degree on the curve is at most $\width_a(\Pi)$ by removing a common power of $s$. By continuity this is at most $C' m rH$ for sufficiently close approximations. Thus the dimension over $L(t)$ of polynomial sections of $V$ with component degrees $\le U$ is at least
\begin{equation}\label{sections}
                       r(U+1)-C' m rH .
\end{equation}
Indeed apply the reduced polynomial basis calculation above to the column space over $L(t)[s]$.

For the analytic version assume each entry of $F$ is a \emph{finite} $L$-linear combination of expressions $Z^\alpha f(\chi_1,\ldots,\chi_j)$, where $\alpha$ is fixed, the $\chi_i$ are fixed characters of positive weight, and the $f$ are fixed power series over $K$ converging near zero at the chosen embedding. Assume the whole support has nonnegative weight near $w$ and that $F(Z)u$ satisfies the bound of Proposition~\ref{budget}. The fixed-germ requirement controls the numerical tail. Small height for each Taylor coefficient separately would not justify this step.

Indeed choose $\delta>0$ strictly below all character weights and $B_1>0$ strictly above all negatives of the prefactor weights. For sufficiently late indices the character moduli are at most $\exp(-\delta T)$ and the prefactors cost at most $\exp(B_1T)$. The finite scalar list costs $\exp(o(T))$. Choose $N$ with $(N+1)\delta>E+2H+B_1+1$. By absolute convergence the tails beyond total degree $N$, multiplied by $u$, are $O(\exp(-(E+1)T))$. Their formal weights before multiplication exceed $E+2H$ throughout a neighborhood. Thus the truncation $G$ satisfies the same exponential bound. This choice is made after the limiting direction is fixed. The dimension of the image of the polynomial sections under $F$ modulo $s^{\lfloor mE\rfloor}$ is at most
\begin{equation}\label{image}
                              C' m rH .
\end{equation}
Indeed use the normalized basis anew for weights $a/m$. The maximum of minors in \eqref{gain} is continuous in the weights. On each of finitely many charts all nonzero rational minors have continuous valuation, and on a tie the normalized bases differ by an invertible integral change. The section coordinates in the normalized basis are integral at zero by its identity block. Diagonalization over the discrete valuation ring on the curve gives the bound by $\sum_i(\lfloor mE\rfloor-m\lambda_i)_+$ with the new normalized valuations, using a fixed slack factor in \eqref{gain}. The tail disappears at that precision. Neither estimate requires a uniform lower bound on nonzero limiting weights.

\section{Orbit fields and coefficients of small height}\label{orbit}
Group the input pairs by multiplicative dependence of their bases. Pass to a common power $q_g$ within each group $g$, leaving the different $q_g$ pairwise multiplicatively independent. Within each group identify arguments equal up to multiplicative dependence. These replacements preserve the value algebras by \cite[Theorem 1.1]{Purity}. Omit zero arguments. Fix the finite data required by the target.

Use \cite[Lemmas 3.1--3.3]{W} in each group. Suppress $g$ for a moment. The orbit has torus coordinates and algebraic matrix entries of log height $O(q^k)$,
\[
 x_{i,k}=\beta_i^{q^k},\quad U_{i,k+1}=U_{i,k}B_i(x_{i,k}),\qquad
 v_{i,k}=c_i U_{i,k}G_i(x_{i,k})^{-1}.
\]
The $B_i$ are polynomial in inverse powers with constant invertible diagonal blocks, negative powers only strictly above those blocks. The $G_i^{\pm1}$ are convergent Laurent matrices over a number field. In the notation of the gauge identity in Section~\ref{univ}, $c_i$ is an algebraic row times $G_i(\beta_i)$. Vectorizing $G_i(x)=A_i(x^{e_i})G_i(x^{q}) B_i(x)^{-1}$ and clearing Laurent poles by a monomial puts its entries in the original value class. We include full transition matrices from the outset by using each row of the identity as an additional initial row. Write $y$ for the $U,v$ entries. Each input value is polynomial in $y$ with coefficients in analytic Mahler germs in the corresponding $x_i$. This representation includes the finite-jet reduction at singular inputs. One can combine systems in one class by direct sums after power substitutions.

Choose a multiplicatively independent basis of the free part of the initial argument group, including the required roots. Choose representatives $\zeta_j$ with $0<|\zeta_j|<1$ by inversion and by multiplying any unit-modulus generators by one contracting generator. Write $Z_j=\zeta_j^{q^k}$. We may use a basis of the actual group modulo torsion of the $\beta_i$. After restriction to a progression, $x_i$ are monomials in $Z$ up to fixed roots of unity, and conversely the $Z_j$ are Laurent monomials in the $x_i$ up to such factors. Equivalently one may remove torsion before choosing the systems by using a common power of all arguments and compatible roots on ramification. Torsion twists of germs are Mahler germs by adjoining the finitely many forward twists. We fix the progression $k=b_0+a_0 p$ of Proposition~\ref{rates}, refined for torsion. The eventual alternative holds also on the shifted residue classes for the polynomial map in $x,U$ used in its proof.

We use two arithmetic facts from Appendix~\ref{appfd} and Appendix~\ref{sep}. A nonzero combination of a fixed finite list from $\overline{\M}$ with coefficients of log height $o(T)$ in a fixed number field has log modulus $o(T)$. For units of height $O(T)$ and log modulus $o(T)$, a nonzero sum of their products with such combinations also has log modulus $o(T)$ by Lemma~\ref{units}. We will also use the following elementary part of that proof. A fixed list of $S$-units of height $O(T)$ with pairwise ratio heights $\ge cT$ admits no nontrivial relation with algebraic coefficients in the fixed field of heights $\le\epsilon T$ for some $\epsilon>0$ eventually. Otherwise pass to heights $o(T)$, choose a relation of shortest length, divide by one term and apply the Subspace Theorem to the remaining terms summing to one. Replacing a largest coordinate by the sum at each place saves the projective height, exponential in $T$ by separation. The resulting homogeneous relation shortens the original one. For two terms use the height bound directly.

\begin{lem}\label{slow}
There is a finitely generated field $L_g$ of algebraic-valued sequences over $\A$ inside $\A(Z,y)$, generated by sequences of height $O(k+1)$ in a fixed number field. It is stable under a progression step and its inverse. Every polynomial test over $\A$ in $Z^{\pm1},y$ that is nonzero modulo eventual equality has on this progression an expansion
\[
       \sum_{\lambda} Z^\lambda E_\lambda(p)
                  +O\big(\exp(-(\omega+\epsilon)q^k)\big),
 \qquad \sum_j(-\log|\zeta_j|)\lambda_j=\omega ,
\]
with a finite nonempty set of distinct rational characters, denominators powers of $q$, and nonzero $E_\lambda$ in the $L_g$-span of monomials in $c=(c_i)_i$. Rational powers mean the actual earlier orbit points. Here $\omega$ is the exponential rate of the test and $\epsilon>0$ may depend on it. This also holds over $L_g$ in place of $\A$.
\end{lem}
\begin{proof}
First consider algebraic-valued polynomials in $x_i^{-1},U$ without the $v$. Every surviving test has rate $\le0$ by the inverse-power expansion of Proposition~\ref{rates}. Those of rate zero have logarithmic height $o(q^k)$. Indeed all partial sums below cuts strictly below zero vanish eventually. Retain only a band $[-\eta,0]$ in the expansion of the last $m$ triangular factors. At fixed sufficiently large $m$, this gives the exact test eventually. Every exponent is nonpositive coordinatewise, so the height is at most
\[
                  C(\eta+q^{-m})q^k+O_m(1).
\]
Use joint heights of $x_{k-m}^{-1},U_{k-m}$ before summing coefficients. Taking $\eta\downarrow0$ proves the assertion. Conversely sublinear height gives rate zero by the product formula.

At bounded $U$-degree these sublinear-height tests form a finite-dimensional space over $\A$. In fact independent such tests remain independent over $\A(Z)$: in any polynomial dependence group equal characters, then apply the algebraic separation fact above to distinct characters. Their ratio heights are $\gg q^k$. The dimension is thus at most the number of $U$-monomials through that degree. The forward progression shift acts injectively on this space, preserving the degree bound by the triangular recursion. Hence it acts bijectively. Solving its constant linear recurrence shows each sequence is an exponential polynomial in $p$ with algebraic bases and coefficients, of height $O(k+1)$.

Let $L_g$ be the field generated by these spaces in all degrees. It is finitely generated: any intermediate field of a finitely generated field extension in characteristic zero is finitely generated, by taking a transcendence basis and the finite relative algebraic closure over that basis. A finite list of the tests therefore generates it. Shift is an automorphism. Its fixed elements under a progression step are just constants since an eventually shift-invariant sequence is eventually constant. Over $\A$ the eventual alternative follows by expansion of scalar coefficients over the number field of the original orbit.

We detail the passage to several equal-weight characters. By the proof of Proposition~\ref{rates}, truncate the $G_i^{-1}$ after substitution for $v$ far enough to give error exponentially smaller than the surviving test. We then have a Laurent polynomial in $x,U$ with coefficients in the span of a fixed list of monomials in $c$ over $\A$. In the expansion at depth $m$ all exponent vectors in the original $x_i$ belong to a fixed compact set $\Lambda$ of finite sums of starting exponents and boundedly many terms $-u/q^j$ in individual coordinates. The starting list and the nonnegative digits $u$ are finite. Every sequence in this set has a componentwise nondecreasing subsequence. The positive scalar weight using $-\log|\beta_i|$ has finite fibers and well-ordered image. By the cut argument of that proposition, just above the first surviving weight $\omega$ there is a gap with surviving partial sum, and cuts below $\omega$ have zero partial sum eventually. Cuts are taken off the compact support. For any fixed cut the partial sum is unchanged by further refinement once the depth is sufficiently large.

For every sufficiently narrow band up to $\omega$, each exponent lies close to a unique point of the fiber above $\omega$ and is coordinatewise at most that point. The last assertion follows by contradiction from the nondecreasing subsequence property. Equivalently, in each digit slot a convergent subsequence either stabilizes or approaches zero from below. Factor out the center character in each cluster. Choose depths $m$ divisible by the progression step and large enough for all denominators. The remaining coefficients are polynomials in $x_{k-m}^{-1},U_{k-m}$ with fixed scalar list in $c$. Combine centers mapping to the same rational character of $Z$ by including their constant torsion ratios, fixed after choosing the progression and compatible powers. More explicitly, if two fractional powers have the same free character, on raising the underlying arguments to a common denominator their ratio is torsion, and its powered value stabilizes on the chosen residue classes. The individual exponents relative to their own centers remain nonpositive.

For precision, the coefficients so obtained are unchanged modulo eventual equality for all sufficiently narrow bands and sufficiently deep expansions. Compare any two such choices. The partial sums agree eventually since the lower cuts are dead and the upper cut is fixed. Divide into the distinct center characters, and expand each coefficient in an $\A$-basis of the fixed scalar list. At depth $m$ and distance $\eta$ in exponent coordinates the algebraic components have heights at most $C(\eta+q^{-m})q^k+O_m(1)$, with $C$ independent of these choices. The finitely many distinct center characters have pairwise ratio heights $\gg q^k$. The algebraic separation fact forces equality componentwise if the allowed width and depth error are small enough. The numbers used for the scalar expansions lie in a fixed number field, since the list is fixed and further coefficients come from the orbit field and torsion. Letting the width shrink proves each fixed component has height $o(q^k)$. It is an inverse-power test at the earlier index and so belongs to $L_g$ by inverse shift invariance. The tail above the fixed cut has a strict exponential saving by taking the fixed depth sufficiently large. At least one component survives. This proves the expansion. Clearing denominators and using the sublinear heights gives the assertion over $L_g$.
\end{proof}

\section{Combining different bases}\label{combine}
Choose $e_g$ to be a finite generating tuple of $L_g$ consisting of the sublinear-height inverse-power polynomial tests constructed in Lemma~\ref{slow}. Each entry is therefore an exponential polynomial on the chosen progression. We need this property of the generators only. General rational functions of these generators need not have finite-dimensional shift span. Take arbitrary sequences of progression indices with $Q_g=q_g^{k_g}$ between positive fixed multiples of $T\to\infty$. The constants of comparison can depend on the sequence. Extract so all polynomial tests in the algebraic orbit entries over $\A$ have an eventual status. Let $L$ denote the field generated by all the $e_g$ over $\A$ on this extraction. Individual fields inject into $L$. No claim that these fields are independent is needed.

\begin{lem}\label{cross}
Finite lists of algebraic orbit tests linearly independent over their individual $L_g$ have products linearly independent over $L$. In particular, if $B_g$ is a transcendence basis chosen from $y_g$ over $L_g(Z_g)$ then the joint $Z,B$ are algebraically independent over $L$.
\end{lem}
\begin{proof}
Distinct joint rational characters have ratio heights $\gg T^{1/2}$ eventually, with constants depending on the characters. Indeed in a basis of the group of all starting numbers modulo torsion, some coordinate of the exponent difference is a nontrivial sum $\sum_g b_g Q_g$ with fixed rational $b_g$. After clearing denominators its absolute value is at least a fixed multiple of $T^{1/2}$ eventually. Otherwise apply the Subspace Theorem to the nonzero terms' powers $Q_g$, with coordinate forms at the primes dividing the bases and one coordinate replaced by the linear combination at infinity. The raw product is $O(T^{-1/2})$ and the projective height is $O(T)$. An infinite fixed relation is impossible by splitting into minimal subsums and using the unit equation theorem, since no ratio of powers from distinct bases repeats infinitely often. One term is immediate. Log height on this finitely generated group modulo torsion is comparable to the norm in lattice coordinates by the unit lattice theorem.

Consequently distinct such characters admit no nontrivial relation with coefficients in a fixed number field of heights $O(\log T)$. Here the pairwise distances can have different orders. In a shortest putative relation on a subsequence take as scale the largest pairwise ratio height, divide by one character and pass to limits of the normalized distances. Combine terms whose mutual normalized distance tends to zero. At least two clusters remain, each nonzero by minimality, with coefficients of height little-oh of this scale. This contradicts the algebraic separation fact. The same reasoning after expansion in a basis over $\A$ proves eventual nonvanishing of a nonempty sum with coefficients in the $L$-span of fixed constants, provided the grouped coefficients survive. If the characters have equal limiting log modulus divided by $T$, division by one character and Lemma~\ref{units} then give log modulus $o(T)$ for the quotient, for constants from $\overline{\M}$.

For each group take a basis of the given span over $L_g$ adapted to increasing rates. This exists because unequal rates give independent elements by domination, so only finitely many rates occur. For a fixed rate use the quotient of the space of tests of at least that rate by those of strictly larger rate, including zero in both spaces. On this quotient the arrays of coefficients in Lemma~\ref{slow} are independent over $L_g$ on that graded piece. Exact cancellation would raise the rate by the strict error, and a nonempty array gives the rate by the preceding paragraph. Use an $\A$-basis of the constant span in that group to write these arrays over $L_g$. Independence of that constant basis persists on adjoining the algebraic-valued sequences, by pointwise evaluation. Products of the constant bases from the different groups are independent over $\A$ by \cite[Theorem 1.1]{Purity}. Thus for each tuple of rates the product arrays are independent over $L$, by extension of scalars and tensoring ordinary matrices of full column rank. Different tuples have disjoint character supports since each separate character determines its own group rate.

In any proposed nonzero combination of product basis elements pass to limits of $Q_g/T$, all positive. Take the rate tuples of smallest limiting total weight. Their leading sum is nonempty and has precisely that limiting weight by the character assertion. All errors and other terms have an exponential saving. This proves independence. The final assertion uses arbitrary finite lists of monomials and the separate independence of $Z_g$ over $L_g$ by the same character argument.
\end{proof}

\begin{lem}\label{delay}
Distinguish one group. Given a nonempty Zariski open subset of the product of the individual loci of the $e_g$ over $\A$, there is a finite bound on backwards progression shifts of the other indices such that all sufficiently late tuples can be moved into the open set, without changing the distinguished index.
\end{lem}
\begin{proof}
Work with a nonzero polynomial function on the product of the affine loci defining a principal open inside the given open. When the open is specified in rational coordinates, clear the finitely many denominators and require their product to be nonzero as well. Expand its value as a finite sum of products of separate regular functions of the $e_g$, using independent lists in the other groups. At least one coefficient in the distinguished group survives eventually. In a nondistinguished group each function in a list is an exponential polynomial and the span of all its shifts is finite dimensional with invertible shift. For a common recurrence order $l$, the evaluations on any $l$ consecutive late indices separate this list: a linear combination vanishing there vanishes on the whole tail and thus is zero. Tensor these evaluation matrices in the other groups. The nonzero coefficient array cannot vanish throughout the product of the backwards windows.
\end{proof}

\section{An equation on the product of the orbit fields}\label{formal}
For now use the full product of the individual progression tails, with indices varying independently. In this section $e=(e_g)_g$ is the generic point of the product of the individual small-parameter loci over $\A$. This product is integral and the separate sequence realizations are faithful on the product grid. Use $B=(B_g)_g$ as in Lemma~\ref{cross}. Let $f_i$ be the requisite analytic columns at arguments $x_i=\chi_i(Z)$, with one column per class after direct sums and adjoining $1$. Characters here may include constant roots of unity. The exponent vectors of these characters, in the direct sum of the group lattices, are pairwise nonproportional and lie in a common positive open half-space. Distinct groups use separate lattices even if they share some initial algebraic numbers.

We explain the field realization carefully. Over $\C$ the ring generated by the algebraic orbit coordinates and all constants in a single group is a domain modulo eventual equality. This follows by expanding constants over a field of definition of the coordinates and using the eventual alternative of Proposition~\ref{rates}. Its fraction field also supplies the values of the columns $f_i$ on the orbit, since iteration from a fixed regular late point expresses them by inverse transition matrices times a fixed complex column. One may always include the full transition matrices among the coordinates. Their entries have the same representation with $c_i$ replaced by the full initial gauge, and their determinants never vanish on the late orbit. For several groups take the tensor product of these rings over $\C$ and localize at the separate denominators. This is a domain by geometric integrality over an algebraically closed field. It injects into functions on the product grid modulo equality on a product of tails, since any independent finite list of functions on a tail can be separated by finitely many evaluations there. In this domain every polynomial identity is valid on an entire product of sufficiently late tails. We use its fraction field as an ambient field, clearing any extra denominators before evaluation.

Over $\A$ the separate Mahler function loci introduce exactly their own relations over the field of the algebraic orbit entries. For a finite list of monomials, a basis over the one-variable rational function field stays independent over $\A$ at all sufficiently late individual iterates. Indeed append $1$, homogenize, and use the lifting theorem \cite[Theorem 2]{AF}. Independent relation vectors at a regular point have independent lifts, and the generic reductions specialize away from finitely many poles. Products of these bases stay independent by \cite[Theorem 1.1]{Purity}, since all evaluated entries belong to the respective inequivalent classes. Clearing denominators proves the assertion because the orbit coordinates are algebraic at each grid point. This also proves faithfulness of the formal character substitutions: a convergent series identity would hold at late numerical points, forcing the indicated rational coefficient identities. Here we take full system columns, including any auxiliary entries required for the iteration and lifting. The separate function fields are regular over their rational function fields by the regularity theorem recalled in \cite{AF}, and remain geometrically integral on extending the base and taking products.

The indeterminates $Z,B$ are independent over $\A(e)$ on the full product by independence in each group and the product grid argument over $\A$. In particular
\[
           E_0=\A(e,B,Z)\big(f_i(\chi_i(Z)):i\big)
\]
is the field of the product of the separate function loci over the displayed base. The original values are algebraic over $E_0$ by the choice of $B_g$. Let $D(T_0)$ be the monic minimal polynomial of the target $\xi$ over $E_0$ inside the ambient field. At least one function locus occurs essentially: a nonzero equation over $\A(e,B,Z)$ would give an algebraic equation for $\xi$ at some grid point on clearing denominators. Take a minimal set of function loci in which all monic coefficients can be expressed. Call these the active loci.

Choose a character on an extreme ray of the cone of active exponent vectors and call its group distinguished. That ray contains just one active class. Use unimodular coordinates $X,Y_1,\ldots,Y_{b-1}$ in which its primitive generator is the $X$-direction. The distinguished germs are one-variable Mahler germs in $X$ by power substitution and torsion twisting. Choose $\omega\in\mathbb R^{b-1}$ positive on the projections to $Y$ of all other active vectors, with rationally independent components. Such weights form the complement of countably many hyperplanes in a nonempty open cone, by exposure of the extreme ray. For $b=1$ there are no transverse variables. The one-variable convention is specified in the next proof.

Clear $D$ to a polynomial in the active germs with Laurent polynomial coefficients in $Z$, polynomial in $e,B$ over a fixed number field. Its degree in $T_0$ is $h$. Multiply by a further monomial to make all Laurent prefactors nonnegative in the original $Z$ coordinates. It still vanishes at $\xi$ on the whole product of late tails by the ambient domain argument. Expanding in a basis of the distinguished function field over the rational function field gives coefficient polynomials in $T_0$ with gcd one over the other function fields and the rational parameters. Indeed, normalize a putative common factor to be monic. It divides the monic minimal polynomial over the full field and therefore equals it. All monic coefficients would then be expressible without the distinguished locus, contrary to minimality. This gcd assertion persists after extending the constant field to $k=\overline{\A(e,B)}$ by Bezout and regularity.

\section{Generic curves and finite specialization}\label{detect}
Write $t=(t_1,\ldots,t_{b-1})$ for independent indeterminates, and
\[
           X=s^{a_1},\qquad Y_j=t_j s^{a_{j+1}},\qquad
           c_1m\le a_1,\quad |a_i|\le C_1m .
\]
Here $c_1,C_1>0$ are fixed, $m\ge1$, and the original $Z$ and all original characters have strictly positive integral $s$-weights. There is no prescribed uniform minimum for their weights divided by $m$ apart from the displayed first bound. Denote by $D_s$ the substituted polynomial.

\begin{lem}\label{curve}
For $0\ne P\in k(t)[s,T_0]$ of bidegree $(u,l)$ with $l\ge1$,
\[
           \ord_s\operatorname{Res}_{T_0}(D_s,P)\le C l u+C_l m .
\]
The constant $C$ is independent of $l,u,a,m$. For every fixed $l_0,U_0$ these same inequalities for $l\le l_0$, $u\le U_0m$ hold on a nonempty Zariski open set of specializations of $e$, with $B$ still generic, taking the algebraic closure of the new constant field. On this open one can also bound the orders of the leading coefficient and discriminant of $D_s$ by fixed multiples of $m$ independent of $l_0,U_0$.
\end{lem}
\begin{proof}
When $b=1$, take the roots directly in an algebraic closure of the distinguished function field. Every root is transcendental over $k(X)$ by the gcd condition and regularity, as in the coefficient comparison below. In this case take the earlier part to be zero, the first coefficient to be the root itself and all transverse monomials to be $1$. Only the specialization in $X$ below is needed. We now describe the transverse step for $b>1$.

Use series in rational $Y$-exponents with only finitely many terms below each bound in the weight $\omega$. This is a complete valued field with algebraically closed coefficient field taken to be an algebraic closure of the distinguished function field over $k(X)$. The support convention is preserved by geometric inversion, and completeness follows by stabilization below each bound. It is algebraically closed. Indeed depress a monic polynomial of degree $d>1$ by translation, and in the nontrivial case scale the variable by a monomial so that all lower coefficients have nonnegative value and at least one has value zero, retaining monicity. This uses divisibility of the value group. Its reduction cannot be a power of a single linear factor, by the missing degree $d-1$ term and characteristic zero. Lift a coprime factorization by Hensel's lemma and induct. The reduction has coefficient field as stated because $\omega$ is injective on the rational lattice.

The other active germs expand in this field because each has positive transverse weight. The field of those germs with the rational parameters embeds faithfully here by the formal independence in Section~\ref{formal}: a zero expansion would give a convergent identity, for instance by first fixing small $X$ and taking the transverse variables on a sufficiently contracting ray. More directly, after clearing denominators, coefficients at each transverse exponent are Laurent polynomials in $X$ for the other germs, with finitely many contributions. Vanishing of all of them gives the formal zero series on the original positive cone. With distinguished germs present the coefficients are instead Laurent series in $X$, with the same coefficient comparison.

Every root $\theta$ of $D$ in this field has a first coefficient $\theta_0(X)$ transcendental over $k(X)$, at some transverse exponent $\rho$. Otherwise the root is a series over $\overline{k(X)}$. The distinguished basis stays independent over such series by regularity and coefficient comparison. The coefficient polynomials giving the gcd condition in Section~\ref{formal} would have a common root, a contradiction. Thus
\[
               \theta=\theta_{<}+Y^\rho(\theta_0+\text{terms of positive weight}),
\]
where $\theta_{<}$ is a finite sum with coefficients algebraic over $k(X)$. The element $\theta_0$ is algebraic over the distinguished Mahler function field. Fix compatible expansions at $X=0$ in an algebraic closure of $k((X))$.

One can perform the curve substitution first in the transverse series field, retaining $t$ as the transverse variables. The coefficient at exponent $\eta$ is transformed by $X=s^{a_1}$ and multiplication by $s^{a'\cdot\eta}$, with $a'=(a_2,\ldots,a_b)$. Use a common Puiseux extension as needed for each finite calculation. Clear denominators of $P$ in $t$ and divide by the monomial of least transverse weight among all its coefficients. This preserves its $s$-order data and the order of the resultant. All remaining exponents have nonnegative transverse weight, and one constant coefficient survives. They can have large positive and negative individual coordinates.

In the transformed series substitute the finite earlier part plus $t^\rho s^{a'\cdot\rho} Z_0$ in $P$. The least transverse weight of its coefficients as a polynomial in $Z_0$ lies between $-C_l'$ and $C_l'$ by the affine change and its inverse. At that weight there is just one exponent vector. Its coefficient polynomial is nonzero, and evaluation at $\theta_0(s^{a_1})$ is nonzero since the polynomial coefficients are algebraic over $k(s)$. This is the leading transverse coefficient of the root evaluation. The $s$-degree cost of a term from $P$ is only $u$: powers of $t$ in $P$ have no associated $s$-shift. All additional shifts come from the finite earlier part and $\rho$, so are $O_l(m)$. In particular the bound is independent of the transverse exponents of the input polynomial.

To see the degree dependence explicitly, clear the fixed algebraic factors from the finite earlier part through degree $l$ using a polynomial of $s$-degree $O_l(m)$, also clearing negative and fractional monomial powers by a fixed ramification if necessary. The coefficients become integral over the polynomial ring, with pole order at infinity at most $u+C_l m$ in the normalization $\ord_\infty s=-1$. This follows by clearing their monic equations before substitution and using the linear occurrence of each test coefficient. To bound the extension degree, take the product of the degrees of equations for the fixed earlier algebraic coefficients and multiply by the common denominator of their exponents and $\rho$. Base change $X=s^{a_1}$ cannot increase these degrees. This bound is independent of $l$ and of the direction. Taking the norm of the cleared polynomial over $k(s)$ gives degrees at most $C l$ and $C u+C_l m$ in $Z_0$ and $s$ respectively. One may alternatively include the fractional powers in this fixed finite extension and clear denominators by integral powers of $s$.

Put $s=\sigma^e$ for a fixed ramification of $\theta_0(X)$ at zero, so the germ becomes $\widetilde\theta_0(\sigma^{a_1})$, with $\widetilde\theta_0(x)=\theta_0(x^e)$. Decompose the norm polynomial by residues of $\sigma$-exponents modulo $a_1$. Nonzero evaluated residues cannot cancel. Proposition~\ref{zero} on any nonzero residue, with argument degree at most
\[
                         e(Cu+C_l m)/a_1 ,
\]
gives the bound $C' l u+C'_l m$ on multiplying orders by $a_1/e$. Other conjugate factors have orders bounded below by $-O_l(m)$ by integrality and the fixed pole order of the germ. This gives the required upper bound for the original leading coefficient. The first transverse term of the resultant is the product of these leading terms times the appropriate power of the leading term of the leading coefficient of $D$, costing another $O_l(m)$. This bounds its $s$-order from above. Indeed the two ways of extracting coefficients agree: after clearing $t$-denominators the resultant is a polynomial expression in the fixed series and Laurent polynomials, with finitely many terms at any bounded $s$-order by positivity, and coefficientwise agreement at each transverse exponent by the support convention.

\paragraph{Why only finitely many open conditions are required.}
For $l\le l_0$, $u\le U_0m$ the last displayed degree is bounded independently of $a,m$ by $a_1\ge c_1m$. For every degree pair needed in Proposition~\ref{zero}, preservation of its bound on that finite polynomial space is a finite rank condition on jets of $\widetilde\theta_0$. Use a full-column-rank minor of the coefficient map through the asserted order, including all possible negative orders. This ensures nonvanishing and the same upper bound even if the specialized germ is no longer known to be transcendental. In particular for the specialized leading polynomial, the norm evaluation is nonzero by this test, which justifies the leading-term computation.

We specify the specialization of the expansions. The following transverse preparation is needed only if $b>1$. In the transverse field choose finite prefixes of the distinct roots, through their indicated coefficients and far enough to give disjoint simple-root Hensel neighborhoods. This is possible since the derivative at each root is nonzero and the omitted weight tends to infinity. Explicitly approximate a root by a prefix $b$, choose a monomial $\pi$ of weight exceeding all retained orders of interest and pairwise coincidence orders, and divide $D(b+\pi T_0)$ by $\pi D'(b)$. The constant term can be made of positive value and every coefficient of degree at least two of positive value by first taking $\pi$ sufficiently small and then the approximation sufficiently close. The finitely many required leading coefficients and vanishings are preserved by specialization, since all expansions before division have finite support below any prescribed bound. Thus the specified earlier parts and first coefficients persist for a full list of distinct roots.

All coefficients in these finite prefixes (the roots themselves when $b=1$) are algebraic over the distinguished function field. Their expansions at $X=0$ after a common finite ramification can be specialized coefficientwise on one open set on a finite cover of the parameter space. Here are details. Take separable equations, clear denominators to coefficients polynomial in $X$ and the fixed germs with parameter coefficients, and use the same simple-root rescaling at a sufficiently accurate finite prefix in $X$. After inversion of finitely many nonzero leading coefficients the remaining coefficients are obtained recursively using only ring operations and the inverse of the leading derivative. Hence they all lie in a single finitely generated ring of algebraic parameter functions over a localization of the parameter coordinate ring. All identities of these expansions are preserved coefficientwise. For the earlier algebraic coefficients also retain their equations over $k(X)$, with nonzero leading coefficients and the same bounds on degrees and integral clearings. The required jet minors and finitely many leading valuations persist on shrinking the open set. This argument uses only finitely many elements algebraic over the parameter field to start the recursions, so after localization a finite dominant cover suffices. For clarity, let $R$ denote the parameter coordinate ring after these localizations. The initial algebraic coefficients needed for the recursions are integral over $R$ after further localization, and adjoining them gives a finite domain $R'$ over $R$. Invert the nonzero elements required for the initial terms and minors by removing the image of their common exceptional locus (the union of their zero sets). This image is closed by finiteness and misses the generic point. Every remaining geometric parameter has a lift. One lift suffices, since the resultant is computed from the original polynomial and the full list of branches is retained at that lift. With $B$ generic, nonvanishing of a polynomial in $(e,B)$ only requires retaining one nonzero coefficient as a polynomial in $B$. This gives the claimed open in $e$. The fixed leading coefficient and discriminant orders are bounded using any one surviving monomial of each in the original Laurent expansion, since the curve map separates distinct monomials. This completes the proof.
\end{proof}

\section{Simultaneous approximation of all branches}\label{surface}
We give the interpolation step separately. Use homogeneous binary forms in the test variable, interpreting univariate polynomials by homogenization to the prescribed degree. A constant invertible change of binary coordinates preserves the coefficient spans below.

Let $\kappa$ be a characteristic-zero field. Suppose $\theta_1,\ldots,\theta_h\in\overline\kappa[[s]]$ are distinct and stable as a set under constant-field conjugation. Assume for every nonzero $P\in\kappa[s,T_0]$ of bidegree $(u,l)$ with $l\ge1$ that
\begin{equation}\label{sumord}
         \sum_j\ord_s P(s,\theta_j)\le C l u+B_l .
\end{equation}
Fix positive integers $J,d,W$. We use sufficiently large absolute constants in the following convenient criterion.

\begin{prop}\label{full}
If
\[
 Jd>256h^2 W,\qquad d>4h,\qquad
 d>4 C(8h W/J),\qquad
 4\max_{1\le l\le 8hW/J} B_l<J
\]
(with empty maximum zero), the space of binary forms $A$ of degree $d$ with coefficients polynomial in $s$ of degrees $\le J$ satisfying
\[
                   \ord_s A(s,\theta_j)\ge W\quad(1\le j\le h)
\]
spans all binary forms of degree $d$ over $\overline\kappa(s)$. Here coefficients in $\overline\kappa$ are allowed.
\end{prop}
\begin{proof}
On $\mathbb P^1_s\times\mathbb P^1_{T_0}$ over $\overline\kappa$ blow up successively the first $W$ centers along each graph at $s=0$, counting each shared center only once. Write $m_i$ for the number of graphs through center $i$, $E_i^*$ for the total transform of the exceptional divisor at creation, and $(j,k)$ for a pulled-back bidegree class. Then
\[
       \sum_i m_i=hW,\quad \sum_i m_i^2\le h^2W,\quad
       K_{\rm surf}=(-2,-2)+\sum_i E_i^* .
\]
The graphs are smooth and transverse to the current fiber component, so each new center is proximate only to its immediate predecessor. In local coordinates this follows by subtracting the current constant term and dividing by $s$. The weights of the children sum to at most the weight of their parent.

Consider the divisor
\[
                     L=(J+1,d+2)-2\sum_i m_i E_i^* .
\]
It has positive square and intersects every exceptional curve nonnegatively by the preceding proximity inequalities. Its intersection with the strict transform of the special fiber is $d+2-2h>0$ and all other vertical fibers give positive intersection.

Suppose a nonvertical irreducible curve has negative intersection. Sum its distinct conjugates to obtain a reduced divisor defined over $\kappa$, still with negative intersection, of bidegree $(u,l)$, $l\ge1$. The line at infinity in the second coordinate is disjoint from the centers and can be excluded. Denote the successive multiplicities by $r_i$. The arithmetic genus formula on the blown-up surface gives
\[
 \sum_i r_i(r_i-1)\le 2ul .
\]
Indeed the original arithmetic genus is $(u-1)(l-1)$ and the final reduced divisor has arithmetic genus at least one minus the number of components, which is at most $l$ since there are no vertical components. Consequently, writing $Z_0=Jl+du$,
\[
 Z_0<2\sum_i m_i r_i
 \le 2hW+2\sqrt{2 h^2 W u l}
 \le 2hW+\sqrt{2h^2W/(Jd)}\,Z_0 .
\]
For the first inequality on the right use Cauchy--Schwarz and $\sum m_i^2\le h^2 W$. Here $r_i\le1+\sqrt{r_i(r_i-1)}$. In particular $l\le 8hW/J$. Each graph contributes at least the sum of the successive multiplicities on its path to the order of the defining polynomial along it, by local pullback. Thus
\[
           Jl+du<2\sum_i m_i r_i\le 2C l u+2B_l,
\]
contrary to the hypotheses. This argument explains why \eqref{sumord} is needed only for polynomials over $\kappa$, although the surface is geometric.

Hence $L$ is nef and big. For the complex formulation of the vanishing theorem one can descend the surface and divisor to a finitely generated field over $\Q$ and embed that field in $\C$. Nefness persists over algebraically closed field extensions. Indeed a curve of negative degree would spread out to a flat family of curves with that degree, yielding a negative component over the original algebraically closed field by specialization. Cohomology commutes with field extension. Kawamata--Viehweg vanishing \cite[Lemma 2.1 and Theorem 2.2 with zero boundary]{KV} gives $H^1(K_{\rm surf}+L)=0$. Add one ordinary fiber away from the centers. The restriction sequence shows that sections of
\[
                  (J,d)-\sum_i(2m_i-1)E_i^*
\]
restrict surjectively to all degree-$d$ forms on that fiber. Each such section comes from a bidegree-$(J,d)$ form with the required contact. Indeed restrict its total pullback to the final strict transform of each graph. Every total exceptional divisor along the path contributes order one and $2m_i-1\ge1$. The fiber surjectivity implies full rank over the rational function field.
\end{proof}

\section{A jet test for the norm of a moving polynomial}\label{norm}
With $D_s$ as in Lemma~\ref{curve}, set $P_p(T_0)=\sum_{i=0}^n p_i T_0^i$ for indeterminates $p_i$ and
\[
                R(p)=\operatorname{Res}(P_p,D_s).
\]
Let $\mathcal P_d$ denote homogeneous forms of degree $d$ in $p$. In the next lemma the functional $v$ assigns a polynomial of $s$-degree at most $U$ to each monomial of $\mathcal P_d$ and is extended linearly over the coefficient field of Laurent series.
\begin{lem}\label{normjet}
Fix $c_1,C_1$ as in Section~\ref{detect} and $C_2>0$. There exist integers $A\ge h$ and a constant $C_3$, independent of $n$, with the following property. Put $d=An$. For the indicated directions, $U\le C_2 d m M$ and sufficiently large $M$ depending on $n$ but independent of $a,m$, if
\[
          \ord_s v(R(p)p^\lambda)\ge C_3 n m M
                       \qquad (|\lambda|=d-h),
\]
then $v=0$. At each such fixed $n,M$ the assertion holds on a nonempty open set of the small parameters, with $B$ generic, for all indicated $a,m$. Here $m$ is a positive integer and the coefficients of the polynomial entries of $v$ lie in $k(t)$.
\end{lem}
\begin{proof}
In this proof only, $e$ denotes a ramification index, distinct from the small parameter tuple. Take $s=z^e$, $e=h!$, so all roots have Laurent series over $\overline{k(t)}$ in $z$. Make a constant change of binary coordinates to keep all roots finite and integral at zero. For instance, choose the new point at infinity outside the finitely many roots of the first nonzero binary coefficient. The transformation may be chosen over $k$. It gives an invertible constant substitution on the $p_i$ and preserves all the contraction hypotheses. Leading coefficient and discriminant orders are $O(e m)$ for the fixed form, since each nonzero fixed series has a monomial of bounded exponents and the curve substitution with indeterminate $t$ separates all monomials. For the leading coefficient use the minimum order among the original coefficients. The monic form $D_0$ then has integral coefficients and its discriminant also has order $O(e m)$.

Use $\kappa=k(t)$. Lemma~\ref{curve} with exponents $ea$ and scale $em$ gives \eqref{sumord} in variable $z$ with $B_l=C_l e m$. An inverse constant binary transformation of a test does not increase either degree. If the affine degree drops, any extra factor from the original point at infinity contributes at most $O_l(e m)$ via the original leading coefficient. Degree zero tests contribute at most $hu$, absorbed by increasing $C$ for the original positive homogeneous degree. Removing the leading coefficient of $D$ only decreases the order.

Choose
\[
 J=\lceil A e m M\rceil,\qquad W=\lceil C_4 n e m M\rceil,\qquad d=A n .
\]
Take $A$ sufficiently large, $C_4=4(C_2 A+A+2)$. Then $Jd/(h^2 W)$ and $dJ/(C h W)$ are as large as required in Proposition~\ref{full}. Also $8hW/J=O(n)$, so the last threshold follows by increasing $M$ at fixed $n$. In particular
\[
                      W>eU+nJ+O_n(e m)
\]
with any prescribed fixed losses of that form after increasing $M$. Take $C_3>2 C_4$.

There is no requirement to make Lemma~\ref{curve} uniform on an open set for unbounded $u/m$. In the proof of Proposition~\ref{full} an obstructing divisor must satisfy $Jl+du<8hW$ before the order estimate is used. Thus it suffices to impose Lemma~\ref{curve} for $l\le 8hW/J$ and $u\le 8hW/d$. The former is bounded at fixed $n$, the latter divided by $em$ is bounded at fixed $M$. Take the common open for these bounds, after $M$ is fixed. This is why the finite specialization assertion suffices.

For every simultaneous approximant $A_0$ from Proposition~\ref{full}, divide by $D_0$ in the affine variable. The quotient $B_0$ is integral over the power series ring in the sense that its coefficients have nonnegative order. The remainder has all coefficients of order $\ge W-O(e m)$, by Vandermonde interpolation at the roots and the discriminant bound. Thus modulo that precision
\[
             \operatorname{Res}(P_p,A_0)
              \equiv \operatorname{Res}(P_p,D_0)
                          \operatorname{Res}(P_p,B_0)
\]
with the appropriate homogeneous degrees. The first factor on the right differs from $R$ by a scalar of order at least $-O_n(e m)$. Applying $v$, whose entries after ramification have degrees $\le eU$, gives a polynomial in $z$ of degree $\le eU+nJ$ and order strictly greater than that degree. It is zero. More explicitly the resulting lower bound on its order is
\[
 \min\{W-O(e m),\ e C_3 n m M-O_n(e m)\}>eU+nJ.
\]
The quotient factor on the right is homogeneous of degree $d-h$ in $p$ with integral series coefficients. Hence this calculation uses precisely the contractions in the hypothesis.

Finally the resultants on the left span $\mathcal P_d$ over $\overline{k(t)}(z)$. Indeed the approximating forms constitute a vector space over an infinite constant field with full rational-function span. A homogeneous polynomial condition on their coefficients holding on the space also holds on its rational-function span, by polarization or coefficient comparison. For arbitrary binary forms of degree $d$ the resultants include products of $d$ independent choices of evaluations of $P_p$ at points of the line. Evaluations span the linear forms by Vandermonde, so their products span $\mathcal P_d$. This proves the lemma.
\end{proof}
\section{Assembly and order of choices}\label{assemble}
In this section we take the test coefficients $p=(p_0,\ldots,p_n)$ integral without normalization, so $H_P=\max_i|p_i|$. Take the fixed equation $D$ of Section~\ref{formal}. Write $B$ for the union of the independent orbit parameters $B_g$, of total length $p_B$. For every degree bound $n$ form
\[
          R(p)=\operatorname{Res}(P_p,D)
\]
with formal degrees $n,h$. Its coefficients are polynomial in $e,B$ and the active separate germs, with polynomial prefactors in the original $Z$. Its degree in $B$ is bounded by a fixed $b_n$. We give the order of choices in detail because the indices for different groups will be allowed to have very unequal scales.

Suppose that $|P_p(\xi)|< H_P^{-C_* n}$ for infinitely many nonzero integer tests of degree at most $n$ with heights $H_P\to\infty$, with $C_*$ fixed below. Put $T=(\log H_P)/M$ for a sufficiently large fixed $M$. In every group choose the last index on its progression with $q_g^{k_g}\le T$. Keep the distinguished index fixed and permit backwards progression shifts in the other groups within any fixed finite windows. Then $Q_g/T$ is bounded above by one, and is bounded below by a positive constant depending on the window. For the distinguished group the lower bound is fixed independently of every window. After the windows and shifts have been chosen, take limits of these ratios on a subsequence. We record two consequences.
\begin{itemize}
\item The original $Z$ and all characters have strictly positive limiting weights at the chosen place. The weights after the fixed coordinate change of Section~\ref{formal} have bounded absolute values. The first weight is bounded below by a fixed positive constant. Thus the constants $c_1,C_1$ in Section~\ref{detect} are fixed before any delays, allowing slack for rational approximation.
\item All heights of the $B_g$ are $O(T)$ with fixed constants. Entries of $e$ have heights $O(\log T)$ in a fixed number field. The finite field of definition and the set of places for the units are independent of all later choices.
\end{itemize}
Fix $d=An$ as specified below. Let $h_L=\binom{L+p_B}{p_B}$, with $h_L=1$ if there are no parameters. Choose $L$ large enough that
\begin{equation}\label{border}
               \dim\mathcal P_d\,(h_L-h_{L-b_n})\le h_L/8.
\end{equation}
Use the column of algebraic sequences
\[
                 u=(p^\rho B^\mu)_{|\rho|=d,\ |\mu|\le L}.
\]
Extract to decide all eventual polynomial identities over $\A$ in all data including $p$. In Section~\ref{st} take the small field generated by $e$ over the fixed number field $K$, choosing $K$ to contain the finitely many algebraic coefficients of the representation. The generators of the small field can be taken from the inverse-power tests themselves, hence are in $K$ on the orbit after one fixed enlargement. This field is a subfield of the one in Lemma~\ref{cross}. The rank $r$ of the column over the small field with $Z$ adjoined is at least $h_L$ by fixing one surviving $p^\rho$ and using Lemma~\ref{cross}. The height parameter $H$ of Proposition~\ref{budget} can be taken to be $C_5 d M$ for a fixed $C_5$ independent of $A$, after increasing $M$ to absorb the height costs depending on $n,L$. Indeed, choose one positive rational integer clearing the entire tuple $B$, of log size $O(T)$, with the same bound for the cleared house. Its $L$-th power clears the column at cost $O(LT)$, whereas $p^\rho$ has log house at most $dMT$.

Use as rows of $F$ the coefficient arrays on this column of
\[
                   B^\lambda p^\eta R(p),\qquad
                   |\lambda|\le L-b_n,\quad |\eta|=d-h.
\]
Expanding the Sylvester determinant in the formal parameters $p,B$ leaves a finite sum of fixed products of convergent germs with Laurent monomial prefactors and coefficients in $K(e)$. All prefactor exponents in the original $Z$ are nonnegative after the clearing of Section~\ref{formal}, and all argument characters have positive weights. Thus the finite-germ hypothesis of Section~\ref{st} holds.

At the actual points their log sizes are at most $-ET+o(T)$ for $E=C_* n M/2$, provided $C_*$ is sufficiently large compared with $A$ and then $M$ sufficiently large at fixed $n,L$. The equation vanishes at $\xi$ on the product of tails. Replacing the constant column of the Sylvester determinant by evaluation at $\xi$ supplies the factor $P_p(\xi)$. The other rows and multipliers cost at most $H_P^{d-1}\exp(O_{n,L}(T))$, with an upper bound independent of the delays. The germs are bounded eventually since all their arguments tend to zero. The inequalities used here involve no lower bounds on these factors.

Use \eqref{sections} and \eqref{image} with $U=\lceil C_6 d m M\rceil$. By taking $C_6$ large enough in terms of $C_5$ and the constants of Section~\ref{st}, the space of polynomial sections has dimension at least $3r(U+1)/4$ and its image modulo $s^{\lfloor m E\rfloor}$ has dimension at most $r(U+1)/4$. Here $m$ is the denominator in an arbitrarily close rational approximation of the limiting weights. The uniformity in the direction in \eqref{degree} is essential.

These choices can be made without knowledge of the eventual relations. First take $C_6$ as above. Apply Lemma~\ref{normjet} with $C_2=C_6+1$ to choose $A,C_3$ independently of $n$. Fix $C_*$ large enough for the row bound and $\lfloor m E\rfloor\ge C_3 n m M$. Then at the given $n$ take $L$ as in \eqref{border}, and finally take $M$ large enough for the estimates and Lemma~\ref{normjet}. At this point the lemma gives a single nonempty open set in the individual small-parameter product with $B$ generic. Apply Lemma~\ref{delay} to choose the delays at each test. Then take the subsequence and the approximation by integral directions. On the extracted small field the tuple $e$ belongs to that open because a fixed defining nonvanishing holds at every late point. More precisely we take a principal open over $\A$ inside the given open and work in the compositum of the extracted small field with $\A$ for this membership test. This does not enlarge the field of definition for the Subspace Theorem. The tuple is allowed to satisfy other relations. Choosing sufficiently high Taylor truncation in Section~\ref{st} at this final stage has no effect on the constants.

The kernel on polynomial sections has dimension at least $r(U+1)/2$. Extend constants and choose $h_L$ generic points of affine $p_B$-space with coordinates independent over the small field and its algebraic constants, using the single empty point when $p_B=0$. Evaluation through degree $L$ is invertible by the evaluation determinant. The same holds through degree $L-b_n$ on the first $h_{L-b_n}$ points. The transpose of full evaluation writes the section coordinates for each $\rho$ as moments of weights at these points, each weight a polynomial of degree at most $U$ in $s$. Setting the weights on the last $h_L-h_{L-b_n}$ points to zero costs at most
\[
               \dim\mathcal P_d\,(h_L-h_{L-b_n})(U+1)
                      \le r(U+1)/8
\]
conditions. There remains a nonzero section in the kernel. Using the smaller evaluation isomorphism on the rows for all $\lambda$ forces, at each remaining point, the functional with these weights to vanish to precision $\lfloor mE\rfloor$ on all $p^\eta R(p)$ for that point. This contradicts Lemma~\ref{normjet}. Each point represents a copy of the generic $B$ after specialization of $e$, and further field extension preserves injectivity in the finite linear system. This proves the pure assertion of Theorem~\ref{main}.

\section{Targets transcendental over the Mahler field}\label{mixed}
It remains to treat $x\in\overline{\E\M}\setminus\overline{\M}$. We give the argument separately to exhibit its dependence on the approximation theorem for $E$-values. In this section $L$ denotes the fraction field of the ring of rational-coefficient broad $E$-values at $1$. Thus $\E=\A L$ by rescaling and expansion in a number field basis \cite[Section 2]{Long}.

\paragraph{Fixed-space assertion (FS).}
For $R>b\ge1$, $\Theta\in L^{R\times b}$ and $\epsilon>0$, there is a nonzero rational subspace $V\subseteq\Q^R$, independent of $Q$, with the following property. For every sufficiently large real $Q$ it has a basis of integral rows $v$ satisfying
\[
 \|v\|_\infty\le Q^{1+\epsilon},\qquad
 \|v\Theta\|_\infty\le Q^{1-R/b+\epsilon}.
\]
We invoke \cite[Lemma 2]{Long}, which gives exactly these exponents and quantifiers by the method of \cite[Section 3]{Barez}. Only the case $\epsilon=1/2$ and large $R/b$ is needed. With no columns the whole space works. A matrix over a fixed finite extension $L'/L$ is handled by expanding each column in a basis, multiplying the column count by $[L':L]$. Constants in reassembling the columns may depend on the fixed matrix. The proof uses only this fixed-matrix assertion. If the rows have a rational relation, a rational line in the kernel suffices.

\paragraph{Orbit representation.}
For any fixed finite list of Mahler values $m=(m_1,\ldots,m_s)$ and every sufficiently large real $T$, one can choose a fixed number field $K\subset\C$, a fixed finite set $S$ of its places including infinity, and tuples $z=z(T)$, $y=y(T)$ in $K$ of fixed lengths with
\begin{align}
 &z_a\text{ an }S\text{-unit},\quad e^{-b_1T}\le |z_a|\le e^{-b_0 T},\qquad
 h(1:z:y)\le c_0T,\label{scaleorbit}\\
 &|y_i|\le1,\qquad z_1^d m_i=\sum_j y_j f_{ij}(z),\label{rep}
\end{align}
where $0<b_0\le b_1$, $d\ge0$ is fixed, $h$ is absolute logarithmic projective height, and the series are convergent near zero with coefficients in $K$. A dummy coordinate $2^{-2^k}$ with $T\le 2^k<2T$ can always be included.

Indeed take $z_a=\alpha_a^{q_a^{k_a}}$ with $T\le q_a^{k_a}<q_a T$, omitting zero arguments. Iterate each companion system along its orbit. At a singular starting point clear denominators to write $D(t)f(t)=B(t)F(t^{q^l})$ after a fixed number of steps into a small regular punctured disk. If $D$ vanishes to order $b$ at the starting point, take the Taylor coefficient of order $b$ there and propagate the derivatives through order $b$ by the chain rule. The iterated matrix has height $O(\sum_{j<k_a}(1+q_a^j))=O(T)$. The coefficients belong to a fixed number field by the scalar Mahler recurrence. This is the finite-jet construction of \cite[\S5]{Long}, \cite[Lemma 3.1]{W}. Multiply the resulting rows by $z_1^d$ with $d$ large enough to ensure boundedness at the chosen embedding. The same representation works for a fixed list of polynomials in the values by expanding products. All absolute values without subscripts refer to the chosen embedding.

\paragraph{Sequences.}
In the relative proof fix a degree $n$ and suppose there are infinitely many violations with heights $H\to\infty$. Write $P(X)=H\sum_{j=0}^n p_jX^j$, so $p_j\in\Q$ and $\|p\|_\infty=1$. Set $T=(\log H)/n$. In particular $h(1:p)\le nT$.
\subsection{A nonvanishing component from the resultant}
Let $G(X)\in (\E\M)[X]$ be an irreducible polynomial for $x$, cleared of denominators to have coefficients polynomial in a fixed list $m$ of Mahler values with coefficients in $\E$. Put $a=\deg G>0$. Fix a finite extension $L'/L$ containing the finitely many $E$-coefficients used in this representation. The distinction between algebraicity over $\M$ and over $\E\M$ enters only in the following lemma.

\begin{lem}\label{res}
For every $n$, expand the formal degree-$(a,n)$ resultant as
\[
 \Res_X(G,\textstyle\sum p_jX^j)=\sum_{i=1}^{s_n} c_i R_i(p),
\]
where $c_i\in L'$ are linearly independent over $\A$ and the $R_i$ are homogeneous forms of degree $a$ in $p$ with coefficients polynomial in $m$ of degree $O(n)$ over a fixed number field. For complex $p$ with $\|p\|_\infty=1$ one has $\max_i|R_i(p)|\ge c(n)>0$.
\end{lem}
\begin{proof}
Expand the Sylvester determinant and take a basis over $\A$ from the monomials in $E$-coefficients occurring in that expansion. The field generated over $\Q$ by the fixed initial $E$-coefficients is finitely generated. Its relative algebraic constants form a number field $K_0$, and the extension of $K_0$ is regular in characteristic zero. Thus it is linearly disjoint from $\A$ over $K_0$. Basis reduction uses only $K_0$ in every degree. Enlarge $K$ once to include it. There are $n$ rows of coefficients of $G$ and $a$ rows of coefficients of the second polynomial. This gives the degree bounds.

Put $B=\E\M$. Interpret the expansion in $B\otimes_{\M}\C$, keeping $E$-coefficients on the left and placing the complex $p$ on the right. Coefficients in $\M$ may go on either side. In this tensor ring $G(1\otimes\lambda)$ is a non-zero-divisor for every $\lambda\in\C$. Indeed, for $\lambda$ algebraic over $\M$, its minimal polynomial over $\M$ is coprime to $G$ in $B[X]$, since otherwise $x$ would be algebraic over $\M$. Bezout makes the evaluated element a unit. For $\lambda$ transcendental, first pass to $B\otimes_{\M}\M(\lambda)$, a localization of $B[t]$, where multiplication by $G(t)$ is injective. Extension of vector spaces from $\M(\lambda)$ to $\C$ preserves injectivity.

The resultant is up to a nonzero complex scalar a product of these factors, with a power of the invertible leading coefficient of $G$ if the second polynomial has degree below $n$. It is therefore nonzero in the tensor ring. Since it equals $\sum c_i\otimes R_i(p)$, the scalar coordinates cannot all vanish. Compactness proves the bound.
\end{proof}

By \eqref{rep}, after multiplying by a common power $z_1^{d' n}$ with fixed $d'$, put $F_i=z_1^{d'n}R_i(p)$. Each $F_i$ is a polynomial in $p,y$ with convergent series in $z$ over $K$ as coefficients. The degrees in $p$ and $y$ are respectively at most $a$ and $O(n)$. Write $F=\sum c_i F_i$. Evaluating the resultant at the roots of $G$ gives
\begin{equation}\label{size}
 |F|\le C(n)|P(x)|/H,\qquad
 \max_i|F_i|\ge c(n)e^{-d' b_1 nT}.
\end{equation}
No bound uniform in $n$ is needed on $c(n)$ or $C(n)$.

\subsection{Compression by the order of evaluated sequences}
Pass to a subsequence on which every polynomial over $K$ in $(p,y,z)$ is either always zero eventually or eventually nonzero, and on which all limits
\[
 \nu(u)=\lim -T^{-1}\log |u|
\]
exist for these polynomials. This uses countability and diagonal extraction. Work modulo eventual equality. Nonzero polynomials as sequences have finite order by the product formula and \eqref{scaleorbit}. The order is nonnegative, additive on products, and at least the minimum on sums. In particular the ring of evaluated polynomials has no zero divisors. For $s\ge0$ write $I_s$ for the elements of order at least $s$ and $I_{>s}$ for those of strictly greater order. The initial form $\operatorname{in}(u)$ of an element of finite order $s$ is its class in $I_s/I_{>s}$. These spaces form the graded ring $\bigoplus_s I_s/I_{>s}$. Set $\nu(0)=+\infty$. All vector spaces below are over $\Q$ unless specified.

Give each $p_j$ weight $n$ and each $y_i,z_a$ weight one. Let $A_r$ be the span of evaluated monomials with $n|\alpha_p|+|\alpha_y|\le r$ and, separately, $|\alpha_z|\le r$, using total degrees in each block. In this definition and below include multiplication by a fixed rational basis of $K$. For some fixed $D\ge1$,
\begin{equation}\label{height}
 0\ne u\in A_r\quad\Longrightarrow\quad \nu(u)\le Dr.
\end{equation}
Indeed the joint affine height of all these monomials is $\le (1+2c_0)rT+O_r(1)$ by taking local maxima. Fixed linear combinations cost $O_u(1)$ more, and the product formula costs at most $[K:\Q]$ at the chosen place. The same argument gives, for an integral combination $u$ of a fixed basis of $A_r$ with coefficients bounded by $e^{2rT}$, whenever its current value is nonzero,
\begin{equation}\label{moving}
 |u|\ge e^{-D r T-O_r(1)}
\end{equation}
after increasing $D$ once. The additive constant can depend on $n$ and the basis.

Let $B_r$ be the corresponding space with the $z$-variables now free of weight, and write
\[
 B(r,l)=B_r/\{u\in B_r:\nu(u)\ge l\},\qquad b(r,l)=\dim B(r,l).
\]
For $l>Dr$ the map $A_r\to B(r,l)$ is injective. Since $\nu(z_a)\ge b_0$, a basis of the quotient can be lifted to bounded monomials times basis elements of $K$ of combined weight at most $r+\lceil l/b_0\rceil$. In particular
\begin{equation}\label{sand}
 \dim A_r\le b(r,l)\le\dim A_{r+\lceil l/b_0\rceil}.
\end{equation}
The point of this quotient is that arbitrarily long Taylor tails have zero image while short arithmetic expressions survive.

Fix an integer $A\ge1$ so large that all $F_i$ have weight at most $An$ with $z$ free, and $A>d'b_1+1$. For any fixed $l$ used below, replace each series by a polynomial truncation of error $O(e^{-(l+1)T})$, possible by convergence and boundedness of $p,y$. Denote the resulting expressions by $f_i$. By \eqref{size} some $f_i$ has $\nu(f_i)\le An$ for $l>An$, since the list is finite. The truncations are fixed polynomials, independent of the sequence index.
\begin{lem}\label{rank}
Given any fixed $\delta>0$ there are constants $C_1,C_2$ independent of $n$ and of the sequence, and integers $r,l$ with
\[
 n^2\le r\le C_1 n^2,\qquad (D+5)r\le l\le C_2 n^2,
\]
such that in $B(r,l)\otimes L'$ the image of multiplication by $f=\sum_i c_i f_i$ on lifts of a basis of $B(r-An,l-An)$ has codimension at most $\delta\dim A_r$.
\end{lem}
\begin{proof}
We first give the dimension comparison carefully. For fixed $C>1$ and integer $u\ge n^2$,
\[
 \dim A_{\lceil Cu\rceil}\le e^{C' n}\dim A_u
\]
for a constant $C'$ independent of $n,u$. Indeed the exponent set of weight at most $\lceil Cu\rceil$ is covered by $e^{O_C(n)}$ translates of the exponent set of weight at most $u$. To see this in $N=n+O(1)$ variables of weights $w_j$, divide exponent $j$ into intervals of integer length $s_j=1+\lfloor u/(Nw_j)\rfloor$. Remainders have weight at most $u$, and the interval indices have sum at most $2(C+1)N$ for our two bounds. Count by stars and bars. Multiplication by each translating monomial cannot increase dimension. This proof also works modulo all relations on the sequence.

For fixed $C$, there is also a comparison with a constant independent of $n$,
\begin{equation}\label{free}
 b(r,l)\le C_3(C)\dim A_r\qquad(l\le Cr).
\end{equation}
Indeed only the $z$-block needs enlargement. Cover its exponents of total degree at most $\lceil Cr/b_0\rceil$ by a bounded number of translates of the $z$-simplex of radius $r$, using the same interval construction in this fixed number of variables. The separate bound on $p,y$ is unchanged.

Choose $J=J_0 n$, $u=JAn$, and consider $r_j=u+jAn$, $l_j=2(D+6)u+jAn$ for $0\le j\le J$, taking $D$ integral. Thus $l_j\ge(D+5)r_j$. By \eqref{free} with $C=2(D+6)+1$, and the first comparison,
\[
 \frac{b(r_J,l_J)}{b(r_0,l_0)}\le C_3(C)e^{C'n}.
\]
Choose an integer $J_0$ such that $\exp((C'+\log C_3(C))/J_0)\le1+\delta/C_3(C)$, enlarging $C_3$ to at least one. Some successive step, ending at $(r,l)$, then has
\[
 b(r,l)-b(r-An,l-An)\le (\delta/C_3(C)) b(r,l)\le\delta\dim A_r.
\]
Choose arbitrary fixed lifts of a basis at the preceding step. Every nonzero rational combination of the lifts has order strictly less than $l-An$. Multiplication by the selected $f_i$ of order at most $An$ sends the lifts to independent classes at the new step. This is the rank for one component. Passing to the sum requires a further argument.

For the combined matrix take a rational basis of the lift space adapted to its filtration by $\nu$. There are only finitely many orders on a finite-dimensional space, since vectors of distinct orders are independent. Write $s=\min_i\nu(f_i)\le An$. At a fixed input order $t<l-An$ the leading map is multiplication by
\[
 \sum_{\nu(f_i)=s}\operatorname{in}(f_i)\otimes c_i
\]
in the associated graded ring extended from $\Q$ to $\C$. This element is a non-zero-divisor, as justified next. Thus an input with first nonzero graded component at $t$ has nonzero output at $t+s<l$. This proves the required rank even over $\C$. Here the scalar extension is formal. We never infer a valuation bound for a numerical sum from the independence of its coefficients.
\end{proof}

\begin{lem}\label{gr}
Let $D_0$ be a domain over $\Q$, and $a_1,\ldots,a_j\in D_0$ not all zero. If $c_1,\ldots,c_j\in\C$ are independent over $\A$, then $\sum a_i\otimes c_i$ is a non-zero-divisor in $D_0\otimes_{\Q}\C$.
\end{lem}
\begin{proof}
It suffices to pass to a finitely generated subfield $F$ of $\operatorname{Frac}(D_0)$ containing all coefficients involved in a putative zero product. All inclusions remain injective by flatness. Over the relative constant field $k=F\cap\A$ (using an embedding into $\C$, or an abstract algebraic closure), $F/k$ is regular. The algebra $F\otimes_{\Q}\C$ is the product over embeddings $\sigma:k\hookrightarrow\C$ of the domains $F\otimes_{k,\sigma}\C$. In each factor the indicated element is nonzero by independence over $\sigma(k)$. This proves the claim. In Lemma~\ref{rank} the domain is the associated graded ring of the algebra of evaluated polynomial sequences, which is a domain by additivity of $\nu$ on nonzero products.
\end{proof}

\subsection{Using the compressed relation}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Write $d_L=[L':L]$ and fix $0<\delta<1/(d_L(D+10))$. Choose $r,l$ from Lemma~\ref{rank}. Suppose $|P(x)|<H^{-C_x n}$ infinitely often for the fixed $n$, where $C_x>C_2+2$ is fixed before choosing the sequence. Then $|F|\le C(n)e^{-C_x n^2 T}$ by \eqref{size}. Consequently $|f|=O(e^{-lT})$.

Take rational lifts $u_1,\ldots,u_R$ of a basis of $A_r$ in the quotient, using the actual elements of $A_r$. Put $W$ equal to the image in Lemma~\ref{rank}. Project the $R$ rows to $(B(r,l)\otimes L')/W$ in fixed coordinates. Expanding over $L$ gives an $R$ by $b$ matrix with $b\le d_L\delta R$. With $Q=e^{rT}$, FS gives a fixed nonzero rational subspace with integral bases of size at most $e^{2rT}$ whose projected coordinates are $O(e^{-(D+7)rT})$. This includes the zero-column case.

To check the evaluation step, lift a basis of $W$ by products $f u'$ with $u'$ from the preceding step, and lift a complementary basis by fixed combinations of bounded monomials. Each $u_j$ is a fixed linear combination of these lifts plus an element of the scalar extension of the discarded space $\nu\ge l$. Such a remainder is a finite combination of rational sequences of order at least $l$, so evaluates to $O(e^{-(l-1)T})$. Thus for any of the integral basis rows $v$ supplied by FS we have
\[
 \left|\sum v_j u_j\right|
 \ll e^{2rT}\big(e^{-lT}+e^{-(l-1)T}\big)+e^{-(D+7)rT}.
\]
All constants can depend on the fixed spaces, never on the index. This is strictly below the nonzero lower bound \eqref{moving} for large $T$. All basis rows therefore evaluate to zero. A fixed nonzero rational row in their common span now evaluates to zero eventually, contradicting the independence of the $u_j$ as sequences. This proves the bound in every degree.
\end{proof}

\appendix
\section{A fixed-degree arithmetic bound}\label{appfd}
The proof uses the orbit representation \eqref{rep} from Section~\ref{mixed} and the classical Subspace Theorem. In particular it is independent of the conclusion of that section and of the fixed-space assertion.
\begin{prop}\label{pure}
For fixed $u_1,\ldots,u_s\in\M$ there exist $c,B>0$ such that every integer vector $p$ with $\sum p_i u_i\ne0$ satisfies
\[
 |\textstyle\sum p_i u_i|\ge c\max(2,\|p\|_\infty)^{-B}.
\]
Consequently every transcendental element of $\overline{\M}$ has finite $w_n$ in each degree.
\end{prop}
\begin{proof}[Proof of Proposition~\ref{pure}]
Clear fixed common denominators in the $u_i$ and use \eqref{rep} for the resulting polynomials. If the assertion fails, take $T=\log\|p\|_\infty\to\infty$ along integer vectors with nonzero forms of size $e^{-\omega(T)}$, meaning smaller than $e^{-CT}$ eventually for every fixed $C$. Absorb products of $p_i$ with the rows in \eqref{rep} into new entries $Y_i$. Thus
\[
 0<|\textstyle\sum Y_i f_i(z)|=e^{-\omega(T)},\qquad h(1:Y:z)=O(T).
\]
Here $Y_i$ need not be bounded. We give the argument for arbitrary sparse sequences, adapting the character construction of \cite[\S5]{Long}.

By diagonal extraction each polynomial over $\A$ in the entries is either zero eventually or nonzero eventually. The ideal of eventual identities is prime. Take limits $w_a=\lim(-\log|z_a|)/T\in[b_0,b_1]$. In the resulting sequence field the distinct Laurent monomials in $z$, modulo constant ratios, are linearly independent over $\A$. Indeed a shortest dependence, evaluated far enough out, has no vanishing proper subsum. The $S$-unit equation theorem \cite{ESS} gives finitely many projective ratios, hence an eventual constant ratio by extraction. All such constants belong to $K$ by evaluation. The group of classes is torsion-free by the same extraction applied to roots of unity, thus free of some rank $d_0\ge1$.

Choose a basis $Y_1,\ldots,Y_h$ from the entries over the field generated by $z$ over $K$. Clear denominators in the remaining expressions by a polynomial in $z$ eventually nonzero, absorbing numerator polynomials into the series. The resulting sum $\sum_{i\le h}Y_i g_i(z)$ is still nonzero and superexponentially small in $T$. Use the order on monomial classes given first by $w\cdot\alpha$ and then by lexicographic order in lattice coordinates. This is well defined and translation invariant. Only finitely many nonnegative exponent vectors have bounded weight. Group each series by classes, including the constant ratios. The subgroup of the exponent lattice giving constant ratios is finitely generated. Beyond a common index the identities for its generators all hold, and hence so do all the identities used for grouping. If all grouped coefficients vanished the sum would vanish by absolute convergence. Fix an index $i_0$ with a first nonzero class $\mu$, using its least-degree representative.

Let $B_L$ now denote a set of minimum-degree representatives for classes of nonnegative total degree at most $L$. Then $|B_L|\asymp L^{d_0}$ by taking independent generators for the lower bound and a lattice box for the upper bound. For large fixed $L$ the degree-$L$ truncation of $g_{i_0}$ has the same first nonzero class. Multiply all $Y_i$ by a common positive integer of log size $O(T)$ to make them integral, denoting the new entries by $Z_i$. Consider the $S$-integral vector
\[
 X=(Z_i z^\nu)_{i\le h,\ \nu\in B_{2L}},\qquad N=h|B_{2L}|.
\]
No fixed proper $K$-linear subspace contains it infinitely often by extraction and the two basis properties.

Use coordinate forms at every place in $S$ except the chosen infinite place $v_*$. There, for each $\lambda\in B_L$, replace the coordinate at $(i_0,[\lambda+\mu])$ by the form evaluating to
\[
 z^\lambda\sum_i Z_i g_i^{[L]}(z).
\]
The bracket denotes the chosen representative and the superscript means truncation. The forms have fixed coefficients in $K$. The pivot submatrix is triangular with nonzero diagonal by the order on classes. For each replacement the ratio to the old absolute value is at most
\[
 O_L(1)\exp\big((C+b_1|\mu|-b_0(L+1))T\big).
\]
Indeed the truncated sum is bounded by the original sum after clearing denominators plus the Taylor tail times $\max |Z_i|$, and $|Z_{i_0}|\ge e^{-O(T)}$. Constant monomial ratios cost only fixed factors.

Write $d_v=[K_v:\Q_v]/[K:\Q]$ with the usual infinite-place convention. Before replacement the log product over rows and places with weights $d_v$ is at most $C'NT$ since the monomials are $S$-units. The coefficients $C,C'$ do not depend on $L$. For large fixed $L$ the replacements save at least $d_{v_*} b_0 L |B_L| T/2$, making the log product at most $-T$. Since the log height is $O_L(T)$, the classical number-field Subspace Theorem \cite{ST} places these vectors in finitely many proper subspaces. More explicitly, dividing at each place by the sup norm in each row gives a product at most $e^{-T}H(X)^{-N}$ by $S$-integrality. Bounded projective heights are harmless by Northcott. This contradiction proves the linear-form assertion.

For $x$ transcendental and algebraic over $\M$, take its fixed minimal polynomial over $\M$. Its resultant with a nonzero degree-at-most-$n$ integer polynomial $P$ is nonzero and is a linear form in finitely many fixed members of $\M$ with integer coefficients $O_n(H(P)^a)$, where $a$ is the minimal polynomial degree. The other conjugate evaluations are $O_n(H(P))$. This gives $w_n(x)<\infty$.
\end{proof}
\section{Separation of units with small moving coefficients}\label{sep}
Use absolute logarithmic heights $h$. A sequence of nonzero numbers in a fixed number field $K$ will be called small at scale $T\to\infty$ in this section if its height is $o(T)$, with zeros also permitted as coefficients. This is a height condition. All unmarked absolute values use one fixed embedding. We use the number-field Subspace Theorem \cite{ST}, with weights $d_v=[K_v:\Q_v]/[K:\Q]$ for ordinary local absolute values. We also use the following fixed-degree input:
\begin{equation}\label{fd}
 a=\sum_j b_j c_j\ne0,\quad c_j\in\overline{\M}\text{ fixed},\quad b_j\in K
 \quad\Longrightarrow\quad
 -\log |a|\ll 1+h(1:b).
\end{equation}
For constants in $\M$ this follows from Proposition~\ref{pure} by clearing a common rational denominator of log size $O_K(1+h(1:b))$ and expanding in a fixed integral basis. For constants algebraic over $\M$ take the field norm from a fixed finite extension of $\M$ containing them. The norm expands as a fixed linear combination of monomials in $b$ with coefficients in $\M$, and the other factors have log modulus bounded above by $O(1+h(1:b))$. This proves \eqref{fd}.

\begin{lem}\label{units}
Suppose $u_i$ are $S$-units of $K$ with $h(u_i)=O(T)$ and $\log|u_i|=o(T)$, and $a_i$ are linear combinations of a fixed finite list from $\overline{\M}$ with small $K$ coefficients. For a fixed number of terms, on any sequence on which the sum is nonzero,
\[
 \log\left|\sum_i u_i a_i\right|=o(T).
\]
\end{lem}
\begin{proof}
Suppose the sum is nonzero and at most $e^{-\epsilon T}$ along a sequence. Take the norm from a fixed finite extension of $\M$ containing the constants, expanding the product. The other factors have modulus at most $e^{o(T)}$. Thus after reducing $\epsilon$ we may assume all constants belong to $\M$, and clearing a common fixed denominator we can take polynomials in finitely many generating values. The expanded units still satisfy the hypotheses. Extract limits of $h(u_i/u_j)/T$ and combine terms at distance zero into one, absorbing their ratios into the small coefficients. Discard zero groups after passing to a subsequence. Remaining distinct groups satisfy $h(u_i/u_j)\ge cT$ for some $c>0$. Each nonzero $a_i$ has $\log|a_i|=o(T)$ by \eqref{fd}.

We first record an algebraic fact. There is an $\eta>0$ such that eventually the $u_i$ admit no nontrivial relation $\sum_i u_i b_i=0$ with $b_i\in K$ of individual heights $\le\eta T$. Otherwise take a subsequence with heights $o(T)$ and a relation with the least possible number of nonzero terms among such sequences. Divide by one term to get $\sum_{i=1}^s X_i=1$ with $X_i$ a unit ratio times a small factor, all nonzero. The case $s=1$ contradicts separation. Otherwise $\log H(X)\gg T$ by pairwise separation. Use coordinates at every place in $S$, replacing a largest one by the sum at that place. Pass to fixed choices. The unnormalized weighted product is $\le H(X)^{-1}e^{o(T)}$, since outside $S$ the factors have total logarithmic cost $o(T)$. Upon normalization it is at most $H(X)^{-s-1}e^{o(T)}$. The Subspace Theorem gives a fixed homogeneous relation infinitely often, contradicting minimality. Here $S$ includes the infinite places throughout.

Fix a small parameter $\tau>0$. Iterate the finitely many generating systems at scale $\tau T$. As in \cite[Section 5]{Long}, using the iteration before the final boundedness rescaling in Section~\ref{mixed}, we obtain
\[
 a_i=\sum_j Y_{ij} f_{ij}(z),\qquad
 e^{-b_1\tau T}\le |z_a|\le e^{-b_0\tau T},
 \qquad h(1:Y:z)\le C\tau T+o(T).
\]
Here $b_0,b_1>0$, the $z_a$ are $S$-units, and the series converge near zero over a fixed number field. The $Y$ include the small coefficients. All field and place enlargements are fixed before applying the algebraic fact. An extra dummy coordinate from iterating $1/2$ is harmless. Choose a common positive integer $D$ of log size at most $C'\tau T+o(T)$ making $DY$ integral. Constants in these linear height bounds are independent of $\tau$.

Take $L=\lfloor\rho/\tau\rfloor$ with $\rho>0$ sufficiently small compared with $\eta$, then $\tau$ sufficiently small compared with $\rho$. Pass to a subsequence deciding eventual zero or eventual nonzero for all polynomial tests on the algebraic data over $K$. Use equality of sequences modulo eventual equality. Let $B_j$ be representatives of monomial classes in $z$ up to total degree $j$, modulo constant ratios. Distinct representatives are independent over $K$ by the unit equation theorem \cite{ESS}, using a minimal relation. Moreover, for fixed $C_0>1$,
\[
 |B_{\lceil C_0 j\rceil}|\le C_1(C_0)|B_j| \quad(j\ge1).
\]
Indeed cover the larger exponent simplex by boundedly many translates of the smaller one by dividing each coordinate into intervals of length $1+\lfloor j/\dim z\rfloor$. This comparison is uniform in the relations of the orbit.

For each $i$ form the $K$-space spanned by $DY_{ij}z^\nu$ for $\nu\in B_{2L}$. After multiplication by $u_i$ these spaces form a direct sum. Indeed each fixed combination within a block has log height at most $C_2(1+2L)\tau T+o(T)$ by the joint height bound, taking local maxima before summing. Here $C_2$ is independent of $L$ and of the chosen constant coefficients. This is below $\eta T$ by the choices above. Choose bases from the indicated generators, times $u_i$, and concatenate to a vector $X$ of dimension $N\ll |B_{2L}|$. It avoids every fixed proper $K$-subspace eventually. Its entries are $S$-integral and its projective log height is $O_L(T)$. The log product of coordinate forms over $S$ with weights is at most $C_3 N\tau T+o(T)$ because both types of units cancel.

At the chosen place use also the rows with evaluations
\[
 z^\lambda \sum_i u_i D\sum_jY_{ij} f_{ij}^{[L]}(z)
       \qquad(\lambda\in B_{\lfloor\kappa L\rfloor}),
\]
where the superscript denotes total-degree truncation. These are fixed $K$-linear forms on $X$. Their absolute values are $\le e^{-b_0 L\tau T/2}$ for small enough $\rho$, large $L$ and late indices. This follows from the small original sum and the Taylor tails, since $\log |u_i|=o(T)$.

Here are details ensuring enough inexpensive pivots. Fix $\kappa>0$ with $b_1\kappa<b_0/16$ and $\kappa<1$. In block one start its basis with a maximal independent subset of the generators whose monomial satisfies $|z^\nu|\le e^{-b_0 L\tau T/4}$, fixing this subset after extraction. The projections of the new rows to block one are independent modulo this span. Indeed for every fixed nonzero choice of coefficients $a_\lambda'\in K$,
\[
 \left|\sum a_\lambda' z^\lambda\right|\ge
 e^{-b_1\kappa L\tau T-o(T)}.
\]
This follows from the Subspace Theorem for the unit vector of the distinct representatives, replacing one coordinate by the indicated form. If the estimate fails by a fixed exponential margin, the normalized product gains that margin, and bounded projective height gives only finitely many lines. The single-term case is immediate. Multiplying by $u_1D$ and the first truncated series combination preserves the lower bound up to $e^{o(T)}$ by \eqref{fd}, $D\ge1$, and the tail bound. Every fixed combination of the initial generators is at most $\exp((-b_0 L/4+C_4)\tau T+o(T))$. This proves independence for large $L$.

We may thus replace as many remaining block-one coordinates as there are new rows, retaining an invertible matrix. Each old pivot has modulus at least $\exp((-b_0 L/4-C_5)\tau T-o(T))$ by the height bound and the fact that it was not in the initial span. The gain per pivot is at least $b_0 L\tau T/8$ eventually. The number of pivots is at least a fixed positive fraction of $N$ by the simplex covering bound. Hence for $\tau$ sufficiently small the total log product is $\le-c' T$ for some $c'>0$. The Subspace Theorem again contradicts eventual independence, as in the proof of \eqref{fd}. In dimension one the product formula suffices. This proves the lemma.
\end{proof}

\section{Rates on a common progression}\label{apprates}
Use the notation of Section~\ref{orbit} for a single common base. The following proof extends the triangular expansion in \cite[Sections 4--5]{W} to several arguments, using Lemma~\ref{units} at the equal-weight terms.
\begin{prop}\label{rates}
In the common-base case there is a progression $k=b+aj$ fixed before any degree choice such that every polynomial test in $x,x^{-1},y$ with coefficients from $\overline{\M}$ is either eventually zero or eventually nonzero with a finite limit of $-q^{-k}\log|\cdot|$ along the progression.
\end{prop}
\begin{proof}
First obtain the eventual alternative on each residue class for tests involving only $x,x^{-1},U$. The combined map is regular and \'etale on the product of the torus and affine space, since $\det B_i$ is a nonzero constant. Apply the \'etale dynamical Mordell--Lang interpolation argument \cite{BGT,Poonen,W} in its uniform form. To specify uniformity, take one unramified odd prime of $K$ away from $q$ where the starting torus coordinates and the determinants are units and all map data and initial fiber coordinates are integral. The orbit enters a cycle modulo the prime. On a residue ball the return in normalized coordinates reduces coefficientwise to an invertible affine map. Raise it to the finite order of this affine reduction. The resulting map is the identity modulo the prime, so its nonnegative iterates interpolate on $\Z_p$ by the binomial series of successive differences, each difference gaining a factor $p$, and $v_p(j!)\le j/(p-1)$. This works on all the finitely many residue balls after taking a common multiple. Strassmann gives the alternative for all $K$-polynomials. Expanding finitely many scalar coefficients in a basis over $K$ extends it to complex coefficients. Refine the progression to make all torsion powers from the initial multiplicative group constant.

Now let $R$ be a general test. Wherever nonzero it is at least $e^{-Cq^k}$ by \eqref{fd}. Substitute the formulas for $v$ and truncate all Laurent germs with error $O(e^{-(C+2)q^k})$, using the height bound. The resulting Laurent polynomial test $S$ in $x,U$ has the eventual alternative. If it vanishes eventually then so does $R$. Otherwise we must check its rate, since it might be much smaller than the truncation error even when $R$ vanishes.

For a nonzero surviving Laurent test $S$ expand the last $M$ factors of each $U_{i,k}$, as in \cite[Section 5]{W}. The terms are
\[
 x_k^\alpha C_{\alpha,M}(U_{k-M},c,\eta),
 \qquad \alpha\in q^{-M}\Z^t,
\]
where $t$ is the number of orbit coordinates $x$, $\eta$ is the tuple of extra constants, and fractional powers use the actual earlier orbit. Degrees in the displayed arguments are bounded independently of $M$. Each coordinate of $\alpha$ is from a finite set of integers plus a bounded number of terms $-u/q^j$, $j\ge1$, with $u$ from a fixed finite nonnegative set. Indeed only a bounded number of strict upper block moves are possible per matrix product. Their product support lies in a compact set $\Lambda$ with the property that every sequence has a componentwise nondecreasing subsequence. This follows by successive extraction in the finitely many slots, allowing zero. With $\gamma_i=-\log|\beta_i|>0$, the scalar weights $\gamma\cdot\Lambda$ are compact and well ordered, and each weight has a finite fiber.

For a cut outside the scalar support the partial sum of terms below the cut is unchanged by refinement once $M$ is large, because one more step changes each weight by $O(q^{-M})$ and the cut is at positive distance from the support. At a fixed such depth the partial sum is a Laurent test in $x_{k-M},U_{k-M}$, so has the eventual alternative. Call the eventually nonzero cuts live. The infimum $w$ of live cuts belongs to the support and the open gap immediately to its right consists of live cuts. Indeed all cuts below the minimum are dead, those above the maximum live, and status is constant in a gap. A right gap exists by well ordering.

Fix a live cut $h_+>w$ in this gap. Take dead cuts $h_-\uparrow w$ and sufficiently large depths $M\to\infty$ in successive fixed choices. The terms in the intervening band sum to an eventually nonzero number. Their exponent vectors are uniformly within $o(1)$ of the finite fiber over $w$ by compactness. Cluster them about this fiber and factor from each cluster its center monomial. All centers have fixed denominators powers of $q$. The residual coefficients are linear combinations of a fixed finite list of monomials in $(c,\eta)$ with algebraic coefficients of joint height
\[
 O\big((\epsilon_M+q^{-M})q^k\big)+O_M(1),\qquad \epsilon_M\to0,
\]
where $\epsilon_M$ bounds the distance to the centers. Indeed use $x_{k-M}$ to powers bounded by $\epsilon_M q^M$ in each coordinate, with positive or negative signs, and bounded powers of $U_{k-M}$. Taking local maxima before summing avoids any factor depending on the number of terms in the coefficient of $q^k$.

Divide the band by one center monomial. The center ratios are $S$-units of height $O(q^k)$ and modulus one. Lemma~\ref{units} now implies that the rate of the band is arbitrarily close to $w$ in the following precise sense. For every $\epsilon>0$, for all sufficiently late choices of cut and depth, its log modulus divided by $q^k$ differs from $-w$ by at most $\epsilon$ for all sufficiently large $k$ depending on the choice. Otherwise take successively larger violating $k$ with $O_M(1)/q^k\to0$ and use the lemma on this diagonal sequence. The tail above $h_+$ is bounded by $\exp((-h_++O(q^{-M}))q^k+O_M(1))$. The sum below $h_-$ vanishes eventually. This proves the rate $w$ for $S$.

Returning to the truncation of $R$, if the rate of $S$ exceeds $C+1$ then $R$ is eventually zero by its nonzero lower bound. Otherwise the error is negligible and $R$ has the same rate. This proves the proposition. In particular all eventual polynomial identities over $K$ along the chosen progression form a prime ideal. No joint good prime for the original rational companion matrices has been used.
\end{proof}

\clearpage\section*{Provenance}
The contributor proposed the research objective and directed the investigation. OpenAI's ChatGPT developed the arguments, drafted the text and assisted with the literature search and internal review. The text is primarily AI-generated. Some parts have been checked and understood by a human. Finite examples were tested using Python and SymPy. These computations play no role in the proof. The manuscript has not undergone independent peer review or formal verification.

\end{document}